\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The arity of submodular expressions and the complexity of recognizing graph cuts}}
\title[Submodular arity and graph cuts]{The arity of submodular expressions and the complexity of recognizing graph cuts}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For each $n\ge4$ there is a submodular cost on $n$ bits with values in $\{0,2,3,4\}$ for which every expression by minimization of a sum of submodular terms needs arity at least $n$. Auxiliary variables may range over arbitrary chains. We obtain matroid rank obstructions and quantitative bounds for approximation.

Every ternary submodular function on three-element chains, or on two finite chains and one binary chain, has a binary expression preserving integrality and forbidden tuples. Recognizing graph-cut expressions is coNP-hard even for strictly increasing, strictly submodular integer quartics. Under the same strict promises the optimal expected query count at fixed error $\eta<1/2$ is $(1-2\eta+o(1))2^n$.
\end{abstract}
\maketitle
The three questions concern the least possible arity, the domains where arity two suffices, and the cost of recognizing those expressions. The first two parts answer Questions~6 and~9--11 of \v Zivn\'y's thesis. The last gives the degree threshold for recognition.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:unitI]{The arity hierarchy and matroid ranks} & \pageref{part:unitI}\\
II. & \hyperref[part:unitII]{Exact binary expressions on short chains} & \pageref{part:unitII}\\
III. & \hyperref[part:unitIII]{Recognition of strictly submodular quartics} & \pageref{part:unitIII}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{The arity hierarchy and matroid ranks}{unitI}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[I:#1]{Theorem~\ref*{I:#1}}}
\newcommand{\pglink}[1]{\hyperref[I:#1]{p.~\pageref*{I:#1}}}

\section{Which arities are necessary?}
A submodular cost on three bits can be minimized over an extra bit after
writing the enlarged problem as a sum of binary costs. Four bits already
admit an obstruction \cite{zcj}. \v Zivn\'y asked whether increasing the
allowed arity eventually suffices for all submodular costs
\cite[pp.~116,119, Question~6]{z}. We determine every step of this hierarchy.

For a finite set $E$, write $x_i=\ind_{\{i\in X\}}$ for $X\subseteq E$.
Submodularity means
\[
 f(U)+f(V)\ \ge\ f(U\cap V)+f(U\cup V).
\]
An expression for $f$ has the form
\begin{equation}\label{I:eq:exp}
 f(x)=\min_y \sum_{\alpha} h_\alpha((x,y)|_{D_\alpha}),
\end{equation}
where the sum and variable set are finite and each $h_\alpha$ is submodular.
We allow arbitrary modular costs (a constant and a sum of unary costs),
nonnegative scaling, pins and repetitions. Arity counts distinct variables in
the scope $D_\alpha$. Write $\subm_k$ for the finite Boolean tables, of any
arity, admitting such an expression on bits with $|D_\alpha|\le k$.
We allow $+\infty$ in the terms. For products of chains we use coordinatewise
minimum and maximum in the inequality.

\begin{maintheorem}\label{I:arity}
One has
\[
 \subm_2=\subm_3\ \subsetneq\ \subm_4\ \subsetneq\ \subm_5\
 \subsetneq\ \cdots .
\]
For every $n\ge4$ an integral polymatroid of total rank four on $n$
elements requires a term of arity at least $n$. The same bound holds for uniform limits
of infima with auxiliary variables on arbitrary chains.
\end{maintheorem}

The four values in Theorem~\ref{I:arity} have a short description.
For $n\ge5$ mark two disjoint pairs. Give the empty set value zero,
each singleton value two and each unmarked pair value three. Give
every other set value four. The obstruction persists through all
successive minimizations, even if the summands can use different
chains. Section~\ref{I:sec:elim} explains how equalities of this small
table force the hidden variables to disappear.

A second family reveals a quantitative obstruction. For a nonnegative
function $f$ on $n$ bits, suppose we ask only for $f\le g\le Df$ with
$g\in\subm_k$. Theorem~\ref{I:dist} forces $k=\Omega(n)$ for bounded $D$,
even for a rank function of a binary matrix after a modular adjustment.
Its proof uses a fractional cover of ordered pairs and applies equally
when every nontrivial cut must be positive.

\medskip
For matroids the possible ranks admit an exact cutoff. At large ground-set
size $n$, every rank from three to $n-3$ contains a witness. If either the rank or the
corank is at most two, integral binary expressions suffice. At each fixed rank
from three onwards the count of indispensable ranks retains even the
second term in the logarithmic enumeration of all matroids. The proof in
Section~\ref{I:sec:ranks} prescribes a small family of rank-three contractions.
Their lines determine the allowable optimal lifts while leaving all
compatible choices of the other hyperplanes free.

\begingroup\setcounter{tocdepth}{1}\endgroup
\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[I:arity]{Arity}&Every hidden bit of the witnesses can be eliminated by a pin or an identification.&\pglink{pf:arity}\\
\hyperref[I:rank]{Rank three}&Pairwise intersections of $m$ lines require $\binom m2$ arguments in one term.&\pglink{pf:rank}\\
\hyperref[I:order]{Expressibility}&One generator must contain the target graph as an induced subgraph.&\pglink{pf:order}\\
\hyperref[I:graphic]{Regular matroids}&Complete graphs on four vertices joined along triangles force all their edge variables into one term.&\pglink{pf:graphic}\\
\hyperref[I:uniform]{Matroid counts}&Sparse paving matroids give the full logarithmic count at every interior rank, uniformly.&\pglink{pf:uniform}\\
\hyperref[I:allranks]{Enumeration}&Prescribing rank-three contractions retains the fixed-rank enumeration constants.&\pglink{pf:allranks}\\
\hyperref[I:many]{Independent generators}&Almost all the entropy of one middle layer survives auxiliary minimization.&\pglink{pf:many}\\
\hyperref[I:dist]{Approximation}&Linear arity is necessary for bounded distortion, even with hidden chains (\pglink{pf:chaindist}).&\pglink{pf:dist}\\
\bottomrule\end{tabularx}\end{center}

The proof uses equality in submodularity on the visible variables to constrain
\emph{all} optimal extensions. For the examples below, a hidden bit always
admits one choice that works throughout the cube and depends on at most one
visible bit. Repeating this observation reduces a statement about arbitrary
minimizations to extremality in the ordinary submodular cone.

\section{Eliminating a hidden variable}\label{I:sec:elim}
Call a pair $U,V$ modular for $f$ when equality holds in submodularity.
Fix a hidden bit in \eqref{I:eq:exp}. Let $A$ consist of inputs admitting an
optimal extension with that bit zero and $B$ of those admitting one with
that bit one. The two sets can overlap.

\begin{lemma}\label{I:lift}
The family $A$ is downward closed, $B$ is upward closed, and they cover
$2^E$. For a modular pair, $A$ is closed under its union and $B$ under
its intersection. Consequently we can remove the bit if
\begin{equation}\label{I:eq:pin}
 E\in A,\qquad \varnothing\in B,\qquad\text{or}\qquad
 \{i\}\in B\ \text{ and }\ E\setminus\{i\}\in A\ \text{ for some }i.
\end{equation}
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:lift}
Take any optimal extensions of a modular pair. Submodularity of the entire
sum bounds the sum at their meet and join from above by $f(U)+f(V)$.
The visible minima give the same lower bound. Both new extensions are
optimal. Comparable pairs give the two order properties. The respective
substitutions in \eqref{I:eq:pin} are $0,1,x_i$. Each retains at least one
optimum at every input. The diagonal and constant maps preserve meet and
join, so all remaining terms are submodular.
\end{proof}

The following reductions explain why a statement about a single bit suffices
even with auxiliary alphabets of unbounded size.

\begin{lemma}\label{I:chains}
For fixed visible arity and fixed scope bound $k$, the finite tables
expressible using finite auxiliary chains form a closed set. It contains every
finite table obtained by taking infima over arbitrary chains with this bound.
If \eqref{I:eq:pin} follows from the order, cover and modular-pair properties
alone, every expression on finite chains reduces by substitution to a sum on
the visible variables without increasing any scope.
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:chains}
Choose one optimal lift of each of the $2^n$ inputs. Restrict each chain
to the values used, number those in order, and identify equal columns of
these lifts with the same numbered alphabet. The selected optima survive.
There are finitely many resulting variables up to renaming. Add together
terms with a common scope. For each choice of scopes, finite domains of
the terms and selected lifts, submodularity, attainment and comparison with
all other feasible lifts are linear weak inequalities and equalities.
Discard domains which fail closure under meet and join. Projection gives
a polyhedron, and there are finitely many choices. Near-optimal lifts on
arbitrary chains give uniform approximation by the same restriction argument.

Encode a chain by its successive threshold bits. The permitted strings
form a sublattice, so setting the cost to infinity off this sublattice
preserves submodularity. Include the order restrictions explicitly.
Apply Lemma~\ref{I:lift} successively. The resulting thresholds of any one
chain are ordered on every input because $f$ is finite. Two different
visible projections are incomparable. Hence each original chain contributes
at most one visible variable to its term.
\end{proof}

The same proof works for finite distributive lattices represented as ideals
of posets. A hidden lattice contributes at most the width of its poset,
since thresholds sent to distinct projections must be incomparable.
Thus the lower bounds below also count the sum of these widths in one scope,
with each bit counted once.

\section{Four values at every arity}
Let $H$ be a simple graph on $E$. Call its edges special and the edges of
the complement $O$ ordinary. Define
\begin{equation}\label{I:eq:g}
 f_H(X)=
 \begin{cases}
 0&X=\varnothing,\\
 2&|X|=1,\\
 3&X\text{ is an ordinary pair},\\
 4&\text{otherwise}.
 \end{cases}
\end{equation}
These are polymatroids. The first increment is two. At a singleton the
increment is one or two, at a pair it is at most one, and subsequently
it vanishes. We use $ij$ for $\{i,j\}$ and $E-i$ for $E\setminus\{i\}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 p/.style={circle,inner sep=1pt,minimum size=5mm,fill=white,draw=MidnightBlue,font=\small},
 ord/.style={line width=1pt,MidnightBlue},sp/.style={line width=1.15pt,BurntOrange,dashed}]
\foreach \x in {0,4.6,9.2}{
 \coordinate (a) at (\x,0);
 \coordinate (b) at (\x+2.2,0);
 \coordinate (z) at (\x+1.1,1.22);
 \ifdim\x pt>3pt
 \fill[MidnightBlue!8] (a)--(z)--(b)--cycle;
 \fi
 \draw[ord](a)--(z)--(b);
 \draw[sp](a)--(b);
 \ifdim\x pt>8pt
 \fill[MidnightBlue!8] (a)--(\x+1.1,-1.22)--(b)--cycle;
 \draw[ord](a)--(\x+1.1,-1.22)node[p]{$w$}--(b);
 \fi
 \node[p] at (a){$a$};\node[p] at (b){$b$};\node[p] at (z){$z$};
}
\draw[->,thick](2.7,.25)--node[above,font=\small]{$3+3$}node[below,font=\small]{$2+4$}(4.1,.25);
\draw[->,thick](7.3,.25)--node[above,font=\small]{$4+4$}node[below,font=\small]{$4+4$}(8.7,.25);
\node[font=\small] at (1.1,-.8){$az,bz\in A$};
\node[font=\small] at (5.7,-.8){$abz\in A$};
\node[font=\small] at (10.3,-1.93){$abzw\in A$};
\end{tikzpicture}
\caption{Two modular unions force a large zero set. Ordinary pairs meeting at
$z$ give the first triangle. A second such triangle meets the first in the
special pair $ab$, which already has full value. Any number of triangles
can therefore be joined along $ab$.}\label{I:fig:tri}
\end{figure}

\begin{proposition}\label{I:graph}
In each of the following cases the properties in Lemma~\ref{I:lift} imply
\eqref{I:eq:pin}, and $f_H$ spans an extreme ray modulo modular functions.
\begin{enumerate}
\item $H$ is one edge and two isolated vertices, or two disjoint edges
and at least one isolated vertex, with no further edges.
\item $H=G\sqcup 3K_2$ for any simple graph $G$.
\item In $O$ each set of at most four vertices has at least four common
neighbors, and the common neighbors of any set of at most two vertices
contain a special pair.
\end{enumerate}
\end{proposition}
\begin{proof}\phantomsection\label{I:pf:graph}
Assume $\varnothing\notin B$. Write $C=\{i:\{i\}\in B\}$. Two members
must be ordinary neighbors, since the singletons of a special pair are
modular. Any common ordinary neighbor $z$ of two members $i,j$ also
belongs to $C$, by intersecting $iz,jz\in B$.

In case 2 an untouched one of the three added edges would have both ends
in $C$ if $|C|\ge2$. Case 3 gives the same contradiction. With two disjoint
edges in case 1, first include an isolated vertex of $H$ if necessary.
This vertex and another member force both ends of an edge missing them.
With one edge and two isolated vertices the rule first includes both
isolated vertices and then the edge. Thus $|C|\le1$.

Take $R=E$ when $C$ is empty and $R=E-i$ when $C=\{i\}$. We claim that
every ordinary pair in $R$ belongs to $A$. If $C$ is empty the ordinary
pairs in $B$ form a matching by modular intersection. For any missing
ordinary pair $jk$, take a common ordinary neighbor $z$. The pairs $jz,kz$
must belong to $A$, so their modular union and downward closure give $jk$.
Such a neighbor exists in all three cases.

If $C=\{i\}$ and $ij$ is ordinary, an ordinary $jk$ in $R$ cannot be in
$B$, since $ij\in B$ and the intersection would put $j$ in $C$.
The only remaining possibility is that $ij,ik$ are both special.
This is impossible in case 1. Otherwise take a common ordinary neighbor
of $i,j,k$ (in case 2 use an added edge disjoint from these vertices,
which here all lie in $G$). The same union argument gives $jk\in A$.

In cases 1 and 2, $R$ contains an intact isolated edge of $H$ unless
$R$ consists of three mutually ordinary neighbors. Figure~\ref{I:fig:tri}
then gives $R\in A$ using the edge, or a single modular union in the
three-vertex exception. In case 3 form, for each special pair in $R$,
the set consisting of that pair and all its common ordinary neighbors
in $R$. Each lies in $A$ by the figure. Any two share at least three
vertices, so their union is modular. These sets cover $R$, since a
vertex and the possible removed vertex have a special pair among
their common ordinary neighbors. This proves \eqref{I:eq:pin}.

For extremality, normalize every submodular summand $h$ of $f_H$ by
subtracting its constant and the modular function of its final marginals
$h(E)-h(E-i)$. Normalized summands are increasing by diminishing returns,
and their sum is unchanged. Write $r=h(E)$ after normalization.
Wherever $f_H$ equals four, $h$ equals $r$. Every modular equality passes
to each summand. Thus for distinct ordinary neighbors $j,k$ of $i$,
\[
 h(ij)+h(ik)=r+h(i).
\]
At degree at least three in $O$ this forces a common incident value.
These vertices are connected and touch every ordinary edge. Indeed in
the four-vertex case they are the two isolated vertices of $H$, and in
the other cases every vertex has ordinary degree at least three and any
two have a common ordinary neighbor. Hence there is one pair value $q$.
Every vertex has at least two ordinary neighbors, so $h(i)=2q-r$.
A special pair gives $2(2q-r)=r$. Consequently $h=(r/4)f_H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:arity}]\phantomsection\label{I:pf:arity}
Use case 1 at every $n$. Lemma~\ref{I:chains} and Proposition~\ref{I:graph}
reduce any purported smaller expression to a sum on the visible variables.
Each resulting term is finite on all inputs. Some normalized summand has
positive total and depends on every variable, whereas the normalization
preserves every missing variable. This is impossible with smaller scopes.

For the initial equality, a finite ternary table is multilinear on bits.
A negative cubic uses $-xyz=\min(0,2-x-y-z)$. A positive cubic can use
\[
 xyz-xy-xz-yz=\min(0,1-x-y-z).
\]
The remaining pair coefficients are nonpositive by submodularity at the
two possible settings of the third bit. Each minimum uses one bit.
For an extended-valued term $h$ with nonempty finite domain, the envelope
$\min_{v:h(v)<\infty}(h(v)+L\|u-v\|_1)$ is finite submodular by joint
submodularity and minimization. As $L$ grows, it agrees on the finite
domain and tends to infinity elsewhere. Finiteness of the assignment
space gives the same visible minima for all sufficiently large $L$.
\end{proof}
\section{Rank three over every infinite field}

\begin{maintheorem}\label{I:rank}
For $m\ge4$, let the points be the edges of $K_m$ and the long lines
be its stars. This is a simple rank-three matroid representable over
every infinite field. Every expression for its rank needs a term of arity
at least $\binom m2$, even with the chain and limit conventions of
Theorem~\ref{I:arity}.
\end{maintheorem}
\begin{proof}\phantomsection\label{I:pf:rank}
Choose $m$ lines in a projective plane over the field. Avoid triple
concurrences and collinear triples of pairwise intersection points except
those lying on a common chosen line. These are finitely many proper
polynomial conditions. To see properness for three edges, a triangle
gives three noncollinear corners. Otherwise there is a leaf. Move its
line so that the corresponding intersection slides along the line of its
neighbor. The other two points are fixed and do not both lie on this line
for a choice without triple concurrences, unless the three edges form a
star. An infinite field avoids this finite union of zero sets.

For the rank function use $A,B,C$ as before and suppose $\varnothing\notin B$.
Every two distinct points are modular, whence $|C|\le1$. Every two distinct
stars form a modular pair of lines meeting in one point. If $C$ is empty,
at most one star lies in $B$, so the remaining stars are in $A$ and cover
the ground set. If $C=\{i\}$, every star missing the point $i$ is in $A$,
since that line and the point form a modular pair with empty intersection.
These $m-2$ stars cover $E-i$. In either case take their union. The first
two stars are modular and each later star meets the preceding union in
at least two points, of rank two. Thus every union is modular and
\eqref{I:eq:pin} holds.

Normalize summands as in Proposition~\ref{I:graph}. For any circuit $D$,
the equalities on independent sets and $r(D)=r(D-j)$ for $j\in D$
force all singleton values of each summand on $D$ to agree. Triples
in stars connect the points. Each independent set therefore has value
proportional to its size, and equality of the rank of a set with that
of its basis gives proportionality everywhere. Apply Lemma~\ref{I:chains}.
\end{proof}

\section{Induced subgraphs and expressive classes}

Let $P_G=f_{G\sqcup3K_2}$. For a family $\mathcal G$ of finite graphs let
$\cut_k(\mathcal G)$ consist of the finite Boolean tables obtained from
$P_G$, $G\in\mathcal G$, and all terms of arity at most $k$ that are
submodular, using \eqref{I:eq:exp} on bits. We include pins, repetitions
and nonnegative scaling, and take $k\ge2$.

\begin{maintheorem}\label{I:order}
If $|V(H)|+6>k$, then
\[
 P_H\in\cut_k(\mathcal G)
 \quad\Longleftrightarrow\quad
 H\text{ is an induced subgraph of some }G\in\mathcal G .
\]
The classes are closed at every arity. For any fixed $k$ their inclusion
order contains a copy of the power set of the positive integers.
Comparison $P_H\in\cut_k(\{G\})$ on graph inputs is NP-complete.
\end{maintheorem}
\begin{proof}\phantomsection\label{I:pf:order}
Pinning unused vertices to zero proves sufficiency. For necessity eliminate
all hidden bits by Proposition~\ref{I:graph}. Some generator has a restriction
$u$ proportional to $P_H$ modulo a modular term, with positive factor.
Every visible variable must occupy a nonempty block of its arguments.
Since there are at least six blocks, the final marginals of $u$ vanish.
Only the constant $u(\varnothing)$ needs subtraction. If any argument
is fixed to one, every pair saturates, contrary to the two pair values.
Thus $u(\varnothing)=0$, the total is four, and the factor is one. The
singleton values force every block to have size one. Reading the pairs
gives an induced embedding of $H\sqcup3K_2$ in $G\sqcup3K_2$.

To cancel the padding, suppose $s$ target padding edges meet the image
of $H$. The portion of $H$ in each is an isolated vertex or an isolated
edge of $H$. At least $s$ of the source padding edges have images in $G$,
with no adjacency to the image of $H$ or to one another. Move the indicated
portions there. This embeds $H$ in $G$.

For closedness compress the optimal columns as in Lemma~\ref{I:chains}.
On the bounded set of remaining bits all generator restrictions take
values in $\{0,2,3,4\}$. Only finitely many tables can occur, even with
an infinite list of generators. Give each available table one nonnegative
coefficient. The same finite polyhedral argument applies. Substitution of
expressions is allowed by using separate auxiliary variables for every
occurrence.

Cycles of distinct lengths greater than $\max(k,3)$ are incomparable
under induced containment. Arbitrary subfamilies give the asserted order
embedding. Finally induced containment has a polynomial certificate.
The clique problem reduces by taking $H$ complete, with bounded clique
sizes dispensable for fixed $k$. Smaller targets are automatically in
the class.
\end{proof}

\section{Graphic ranks and subgraph containment}

For a matroid $M$ on $E$ say its rank is \emph{indispensable} if it cannot be obtained from all submodular terms of arity less than $|E|$ together with the ranks of all nonisomorphic matroids on $|E|$ elements. We allow the chain and limit conventions of Theorem~\ref{I:arity}, with Boolean arguments for the rank terms. Thus a family of such ranks is mutually indispensable.

\begin{lemma}\label{I:ranktest}
Suppose $M$ is simple and connected on at least three elements and the order, cover and modular-pair conditions of Lemma~\ref{I:lift} force \eqref{I:eq:pin} for $r_M$. Then its rank is indispensable.
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:ranktest}
The finite list of additional Boolean generators does not affect the closedness argument of Lemma~\ref{I:chains}. After compression, restrictions of these generators form a finite list on the remaining bits. Give each restriction a nonnegative coefficient. Boolean auxiliary variables in rank arguments retain their two-element domains, or are pinned if constant. The same finite union of polyhedral projections therefore suffices. Now eliminate the hidden variables.

Normalize the resulting summands by their constants and final marginals as in Proposition~\ref{I:graph}. There are no coloops, so they sum to $r_M$. On an independent set each normalized summand is the sum of its singleton values. On a circuit, deleting any element preserves the total rank and hence each increasing summand. This equates the singleton values on the circuit. Connectivity equates all singleton values and taking bases gives proportionality on all sets. Some term is a positive multiple of $r_M$ after normalization, hence uses every element. A rank term with $|E|$ arguments must therefore use them by a permutation. A loop or coloop would give zero at the corresponding normalized singleton. Thus the original rank term has no such elements and the multiple equals one. This proves the claim.
\end{proof}

\begin{maintheorem}\label{I:graphic}
For every $n\ge12$ there is a simple graphic matroid on $n$ elements whose rank is indispensable. In particular one can require arity $n$ for a regular matroid, representable over every field.
\end{maintheorem}
\begin{proof}\phantomsection\label{I:pf:graphic}
Take a triangle of vertices, add $t\ge1$ further vertices adjacent to the whole triangle and include any graph on the $t$ new vertices. In the cycle matroid start with the triangle and one further vertex, a copy of $K_4$. Its four triangles give the configuration of Theorem~\ref{I:rank} for $m=4$ by labelling each edge by the opposite pair. Attach each remaining vertex with its three edges as another $K_4$ on the same triangle. Finally include each extra edge $xy$ by taking the $K_4$ on $x,y$ and two triangle vertices.

At each attachment the previous edge set $D$ and the new six-set $L$ form a modular pair for rank. In the vertex step the intersection is the triangle of rank two and the rank increases by one. In the edge step the intersection is $K_4$ minus one edge of rank three and the rank does not increase. In both steps deleting one point from the intersection preserves its rank. Every edge in each piece lies in a circuit.

Suppose $\varnothing\notin B$ and let $C$ be the set of points whose singletons belong to $B$. Simplicity gives $|C|\le1$. On every six-set Lemma~\ref{I:lift} and the elimination property of Theorem~\ref{I:rank} give $L\setminus C\in A$. Inductively $D\setminus C$ and $L\setminus C$ are still modular, since the ranks of the two sets, the intersection and the union are unchanged by the possible deletion. Their union therefore belongs to $A$. This proves \eqref{I:eq:pin}. The overlapping copies of $K_4$ connect the matroid, so Lemma~\ref{I:ranktest} applies. The possible sizes range from $3+3t$ through $3+3t+\binom t2$. For $t\ge3$ these intervals cover every $n\ge12$.
\end{proof}

\begin{lemma}\label{I:lines}
Let a simple graph $H$ of minimum degree at least three have a vertex ordering starting with a four-clique in which every later vertex is adjacent to the previous four. Alternatively let $H$ be the join of a four-clique with an arbitrary graph. Use its edges as the points of a simple rank-three matroid and require each vertex star to be a line. Other lines may be present. The conditions of Lemma~\ref{I:ranktest} hold.
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:lines}
As before suppose $\varnothing\notin B$ and let $C$ consist of points whose singleton is in $B$. Simplicity gives $|C|\le1$. When $C$ is empty, the stars in $B$ are indexed by an independent vertex set, since two stars meeting in a point are modular. Remove those vertices. When $C=\{i\}$, remove the two ends of edge $i$. Every remaining star belongs to $A$ since a line missing point $i$ forms a modular pair with that singleton. In both cases the remaining stars cover exactly $E\setminus C$.

At least two initial clique vertices survive, and every later surviving vertex has at least two earlier surviving neighbours. Indeed at most one of four consecutive clique vertices is in an independent set, and deleting two arbitrary vertices leaves at least two. For a join use the initial four throughout. The first two surviving stars meet at a point. Each later one meets the preceding union in at least two points and hence in rank two. The unions are modular, so $E\setminus C\in A$. Triples on stars connect the matroid. The proof uses no other lines.
\end{proof}

\begin{maintheorem}\label{I:lineorder}
For a graph $G$ let $M_G$ have as points the edges of the join of $K_4$ and $G$, with only the stars as long lines. These simple rank-three matroids are representable over every infinite field. Their ranks are indispensable, and realize every size $n\ge18$.

For $|E(M_H)|>k\ge2$, the rank of $M_H$ is expressible from the ranks of $M_G$, $G\in\mathcal G$, and submodular terms of arity at most $k$ if and only if $H$ is a subgraph of some $G\in\mathcal G$. The equivalence holds in the closure. Consequently comparison on graph inputs is NP-complete, and even these rank-three generators give continuum many distinct closed classes.
\end{maintheorem}
\begin{proof}\phantomsection\label{I:pf:lineorder}
Restrict the projective construction of Theorem~\ref{I:rank} to the chosen edges and apply Lemmas~\ref{I:lines} and~\ref{I:ranktest}. The size intervals are $6+4t$ through $6+4t+\binom t2$, covering all sizes from $t=3$ onwards.

For necessity, after compression even an infinite list of these rank generators gives just finitely many restrictions because all entries belong to $\{0,1,2,3\}$. Elimination and proportionality give a full-scope restriction of some $r_{M_G}$ whose normalization is $\lambda r_{M_H}$, $\lambda>0$. The normalization is integral and every target singleton has value one, so $\lambda\ge1$. The normalized total is at most three, forcing $\lambda=1$, no arguments pinned at one and zero final marginals. Simplicity forces each visible block to be a singleton. The restriction is thus a point embedding preserving all ranks.

Each source star contains at least three points, so maps into a target star. Distinct stars have distinct images as lines since their union has rank three. Each edge then maps to the edge between the indicated vertices. This is a subgraph embedding of the joins. We may move the image of the source four-clique onto the target four-clique. If a source clique vertex maps outside it, exchange its image with an occupied target clique vertex outside the image of the source clique, or move to an unoccupied one. All required adjacencies persist since the displaced image was adjacent to every other image. Repetition gives an embedding of $H$ in $G$. Conversely a subgraph embedding of the joins gives a restriction of the matroid, since a triple is dependent exactly when its three edges have a common end. The complexity and cardinality assertions follow from cliques and the antichain of cycles as in Theorem~\ref{I:order}.
\end{proof}

\section{Counting matroids uniformly in the rank}\label{I:sec:count}

Let $m(n,r),p(n,r),s(n,r)$ count respectively all, paving and sparse
paving matroids of rank $r$ on $[n]$. In a paving matroid every
$(r-1)$-set is independent. A matroid is sparse paving if it and its dual are paving. Write $N=\binom nr$. Logarithms in the counting
arguments are natural.

\begin{maintheorem}[Uniform comparison]\label{I:uniform}
Uniformly for $3\le r\le n-3$,
\[
                  \log s(n,r)\sim\log m(n,r).
\]
More precisely, for $3\le r\le n/2$,
\begin{align}
  0\le\log\frac{m(n,r)}{s(n,r)}
  &\le C\frac{N}{nr}
  \begin{cases}
  \log n,&r\le\sqrt n,\\
  \log^2 n,&r>\sqrt n,
  \end{cases}\label{I:eq:overhead}\\
  \log s(n,r)&\ge c\frac Nn
         \max\left\{1,\frac{\log r\,\log n}{r}\right\}.\label{I:eq:lower}
\end{align}
For $n/2<r\le n-3$ use $n-r$ on the right of both bounds.
\end{maintheorem}

Pendavingh and van der Pol proved the logarithmic equivalence for the
total counts \cite{pp} and at every fixed rank from three onwards
\cite{fix}. The rank in Theorem~\ref{I:uniform} can be any function of $n$
in the indicated interval. For slowly growing rank there are more
precise estimates \cite{bf}. We give the comparison separately since
it concerns all matroids, independently of submodular expressions.

\subsection{Stable sets}\phantomsection\label{I:pf:uniform}
Write $J$ for the Johnson graph on the $r$-sets, adjacent at one exchange.
Its stable sets are exactly the possible lists of circuit-hyperplanes of
sparse paving matroids. Indeed the hyperplanes of a paving matroid
partition the $(r-1)$-sets by containment. Conversely take any list of
proper blocks of size at least $r$ meeting pairwise in at most $r-2$
points and complete it by the uncovered $(r-1)$-sets. The $r$-sets
in none of the blocks are bases. Each $(r-1)$-set extends to one,
and for a basis $D$, $x\in D$ and another basis $D'$, if $x\notin D'$
the block on $D-x$ misses some $y\in D'\setminus D$, giving exchange.
The blocks are then precisely the hyperplanes. Dual paving says that
every hyperplane has size at most $r$, proving the correspondence.

Colouring by the sum of the labels modulo $n$ gives a stable set of
size at least $N/n$, and all its subsets are stable. To obtain the
other bound in \eqref{I:eq:lower}, sample the vertices of $J$
independently with probability $q=1/(10n\sqrt r)$. The degree is
$r(n-r)$ and adjacent vertices have $n-2$ common neighbours. Thus the
expected numbers of sampled edges and triangles are at most
$qN\sqrt r/20$ and $qN/600$, respectively. With probability at least
$1/2$ for large $n$ the sample contains at least $qN/2$ vertices,
at most $qN\sqrt r$ edges and at most $qN/8$ triangles, by the variance
bound and Markov's inequality. Delete a vertex of each triangle and
vertices of degree greater than $16\sqrt r$. At least $qN/4$ vertices
remain.

We recall a short form of the neighbourhood argument for triangle-free graphs \cite{djpr}. For a uniform
random stable set $I$ in a triangle-free graph of maximum degree at most
$D\ge2$, condition on the configuration outside the closed neighbourhood
of $v$. If $j$ neighbours are available, the conditional expected value of
$D\ind_{\{v\in I\}}+|I\cap N(v)|$ is
\[
                          \frac{D+j2^{j-1}}{1+2^j}.
\]
It is at least $c\log D$ by splitting at $j=\tfrac12\log_2 D$.
Sum over vertices and use $2D|I|$ as an upper bound for the sum.
It follows that with probability at least $1/2$ the original sample
contains a stable set of size $h\ge cN\log r/(nr)$, with $h$ a fixed
integer threshold. The union bound gives $s(n,r)q^h\ge1/2$.
This proves \eqref{I:eq:lower}.

\subsection{Small ranks}
For $3\le r\le\sqrt n$ the erection bound and the paving bound
of Pendavingh and van der Pol \cite[Lemma~21 and Theorem~4]{fix} give
\[
 m(n,r)\le m(n,r-1)p(n,r),\qquad
 \log p(n,j)\le \frac{\binom nj}{n-j+1}\log(e(n-j+1))\quad(j\ge3).
\]
At rank two the parallel classes and the loops determine the matroid. Iteration gives
\[
 \log m(n,r-1)=O\left(\binom n{r-1}\frac{\log n}{n}\right)
               =O\left(\frac{N\log n}{nr}\right),
\]
since $r^2\le n$ and the binomial coefficients decrease geometrically as the index drops from $r-1$.

For a paving matroid record its hyperplanes of size $r$ by one stable set.
For each hyperplane $H$ of size $r+a$ with $a\ge1$, mark a representative
$r$-set in it and list the $a$ additional elements. Since
$\binom{r+a}{r-1}\ge c ar^2$ for $r\ge3$ (start at $a=1$ and take
successive differences), the sum of the $a$ is $O(N/(nr))$.
The representatives form a subset of an $N$-set of this size, so
specifying them costs $O(N\log n/(nr))$ bits by the binomial bound.
Writing the extra labels with separators in the order of the
representatives costs as much. This proves the first case of
\eqref{I:eq:overhead}.

\subsection{Large ranks}
Suppose $\sqrt n<r\le n/2$. We adapt the Johnson graph encoding of
\cite[Section~3]{pp}. The additional observation is that a single
representative suffices for each hyperplane encountered, and each
extra label that cannot be inferred from a short circuit accounts for
order $r^2$ independent sets in that hyperplane.

Record loops and coloops. If at least $r/2$ elements are coloops or
at least $(n-r)/2$ elements are loops, record directly the status of
the $r$-sets containing all coloops and avoiding all loops. Their number
is at most $N\exp(-cr)$, by sampling without replacement. Otherwise
record the list of circuits of size at most $L=\lfloor r/3\rfloor$,
using a bit for each candidate. This also costs at most $N\exp(-cr)$
bits for large $n$, by comparing the binomial coefficients up to $L$
with those at $\lfloor 2r/3\rfloor$.

Start with the family $\mathcal A$ of $r$-sets containing no recorded
circuit. While the induced maximum degree is at least $r/2$, inspect
a vertex of maximum degree, with fixed tie breaking. If it is a basis
remove it. Otherwise put it in $S$ and remove it and all its remaining
neighbours. The list $S$ determines the entire run given the short
circuits. To bound its size put $a=|\mathcal A|$. Counting pairs
containing a common $(r-1)$-set and applying Cauchy--Schwarz gives
average degree at least
\[
                      r\big((n-r+1)a/N-1\big).
\]
While $a\ge 2N/(n-r+1)$ each selection for $S$ therefore removes at
least $cra n/N$ vertices. Below this threshold it removes at least
$r/2$. Consequently $|S|=O(N\log n/(nr))$.

Mark in $S$ the vertices of rank at most $r-2$. All their neighbours
are dependent. Each other $X\in S$ contains a unique circuit $C_X$
and spans a hyperplane $H_X$. Record the collection of distinct $C_X$
without associating them to vertices, since containment in $X$ identifies
the circuit. Both this collection and $S$ have at most $O(N\log n/(nr))$
members from universes of size at most $(n+1)N$. The joint cost is
$O(N\log^2 n/(nr))$ bits.

For each distinct $H_X$ mark just one such $X$ in $S$. If $y\notin X$
and $X+y$ contains a recorded short circuit, it contains $y$ in that
circuit and $y\in H_X$. List the other elements $y$ of $H_X\setminus X$
explicitly. For each such $y$ and each $x\in C_X$, the set $X-x$ is
a basis of $H_X$. The fundamental circuit of $y$ on that basis has
more than $L$ elements. Hence at least $L$ choices of $z$ give
independent sets
\[
                            X-\{x,z\}+y
\]
of size $r-1$. At most two ordered pairs give the same set, different
$y$ give different sets, and the sets for different hyperplanes are
disjoint as families since each spans its hyperplane. As $|C_X|>L$,
there are at most $2\binom n{r-1}/L^2=O(N/(nr))$ listed elements in
total. Thus the lists with separators fit the bound. All the hyperplanes
are recovered, and mere containment now identifies $H_X$ even for
unmarked $X$. A neighbour $X-x+y$ is a basis exactly when
$x\in C_X$ and $y\notin H_X$. This recovers all statuses outside the
final $\mathcal A$.

For completeness consider a remaining vertex $X$. In its array of
exchanges there is a row indexed by a noncoloop and a column indexed
by a nonloop both entirely outside $\mathcal A$, by the degree bound
and the counts of loops and coloops. If either contains no basis,
$X$ is dependent by basis exchange. Among the dependent vertices
still undecided record a maximal stable set $T$. For $X\in T$ the
known row and column each contain a basis. Thus $X$ has rank $r-1$,
the basis positions in that column identify $C_X$, and those in that
row identify the complement of $H_X$. This determines the status of
all neighbours of $X$. All undecided vertices left over are bases by
maximality. The cost of $T$ is at most $\log_2 s(n,r)$ bits up to
rounding. This proves \eqref{I:eq:overhead}.

For growing $r\le\sqrt n$, division by \eqref{I:eq:lower} gives relative
error $O(1/\log r)$, and for $r>\sqrt n$ it gives $O(\log^2 n/r)$.
At bounded rank use \cite[Equation~(2)]{fix}. Duality proves the
uniform assertion.

\section{How many matroid ranks are indispensable?}\label{I:sec:ranks}
Let $I(n,r)$ count nonisomorphic matroids on $n$ elements of rank
$r$ whose rank function is indispensable. Let $I_{\rm pav}$ and
$I_{\rm sp}$ count just the paving and sparse paving examples.
Write $I(n)=\sum_r I(n,r)$ and $m(n)=\sum_r m(n,r)$.

\begin{maintheorem}\label{I:allranks}
For all sufficiently large $n$, indispensable sparse paving ranks
exist in every rank $3\le r\le n-3$. Uniformly in this range,
\[
 \log I_{\rm sp}(n,r)\sim \log I(n,r)\sim\log m(n,r).
\]
In particular $\log I(n)\sim\log m(n)$. With $u=\min(r,n-r)$,
\[
 0\le\log s(n,r)-\log I_{\rm sp}(n,r)\le Cnu^2\log n.
\]
For $3\le r\le n-3$ one also has
$\log I_{\rm pav}(n,r)\sim\log p(n,r)$ uniformly.
For each fixed $r\ge3$ the sharper asymptotic is
\[
 \log I(n,r)=\frac{n^{r-1}}{r!}\big(\log n+\log c_r+o(1)\big),
 \quad c_3=\frac{1+\sqrt3}{2}\exp(\sqrt3/2-3),\qquad
 c_r=e^{1-r}\quad(r\ge4).
\]
The same formula holds in fixed corank $r$. For $I_{\rm sp}$ the
constant is $e^{1-r}$ at every fixed rank or corank $r\ge3$.
\end{maintheorem}

We prescribe a small number of hyperplanes. They give enough
rank-three contractions to eliminate every hidden variable. For
sparse paving matroids the prescribed long lines of each contraction
must all have size three.

\begin{lemma}\label{I:grid}
On every sufficiently large set of $b$ points there is a list of
$O(b)$ triples with no repeated pair, and six further pairs outside
the triples, with the following property. In any simple rank-three
matroid in which the triples and the six pairs are lines, the conditions
of Lemma~\ref{I:ranktest} hold. The number of occurrences of any one
point is bounded by an absolute constant.
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:grid}
Use a $4$ by $4$ array of points and two disjoint triples of additional
points $R$ and $Q$. In each row partition the six pairs of cells into
the three perfect matchings. To each pair append the point of $R$
indexing its matching. Do the same in the columns with $Q$. Require
the three pairs inside each of $R,Q$ to be two-point lines.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.76,every node/.style={font=\small}]
\foreach \i in {1,...,4}{
  \draw[MidnightBlue!28,line width=4pt] (0,-\i)--(3,-\i);
  \draw[BurntOrange!26,line width=4pt] (\i-1,-1)--(\i-1,-4);
  \foreach \j in {0,...,3} \fill (\j,-\i) circle (.068);
}
\foreach \i in {1,2,3}{
  \node[MidnightBlue] at (-.93,-\i-.48) {$R_{\i}$};
  \node[BurntOrange] at (\i-0.5,-.35) {$Q_{\i}$};
}
\foreach \i in {1,2,3}{
  \begin{scope}[shift={(2.7+2.25*\i,-2.08)}]
  \coordinate (A) at (0,0);\coordinate (B) at (1.35,0);
  \coordinate (C) at (0,-1.35);\coordinate (D) at (1.35,-1.35);
  \ifnum\i=1 \draw[MidnightBlue,thick] (A)--(B) (C)--(D);\fi
  \ifnum\i=2 \draw[MidnightBlue,thick] (A)--(C) (B)--(D);\fi
  \ifnum\i=3 \draw[MidnightBlue,thick] (A)--(D) (B)--(C);\fi
  \foreach \a/\b/\c in {A/above/1,B/above/2,C/below/3,D/below/4}
       {\fill (\a) circle (.068) node[\b] {\c};}
  \node[MidnightBlue] at (.675,.95) {$R_{\i}$};
  \end{scope}
}
\end{tikzpicture}
\caption{In one row, each edge of the matching indexed by $R_i$
forms a triple with $R_i$. The four columns use a second set of
three indices. One of the two sets of indices survives any deletion.}
\end{figure}

Suppose $\varnothing\notin B$ and let $C$ be the set of points
whose singleton belongs to $B$. As in Lemma~\ref{I:lines}, $|C|\le1$.
If $C$ is empty, two intersecting triple lines cannot both be in $B$.
If $C$ is nonempty, every triple line avoiding $C$ belongs to $A$.

Choose the row system if $C$ misses $R$ and otherwise the column
system. Suppose it is the rows. In one row every two of its six
triples meet. If none of the four cells is deleted, at least five
triples belong to $A$. Two complete matchings with their indices
give the four star lines of $K_4$ on six points. Indeed the four
triples meet pairwise in distinct points. Their union belongs to $A$
by successive modular unions, and a fifth triple adds the last index
since its two cells are present. If a cell belongs to $C$, the three
surviving triples are the sides of a triangle on the other three cells
with distinct indices. Again the first two meet in a point and the
third in two points of their union. Thus each row with its three
indices, less $C$, belongs to $A$. The common intersection $R$ has
rank three by the prescribed pairs. Modular unions now give all
surviving cells and $R$. Each missing index of $Q$ outside $C$ is
added by a column triple on two surviving cells. Interchanging rows
and columns proves the other case.

Add further points in order. For each new point choose two disjoint
unused pairs among the earlier points and extend each to a triple
with the new point. For the first 22 additions one may choose among
the original 16 cells. Initially 72 pairs of cells lie in different
rows and different columns. At most 42 are used before the last of
these choices. Subsequently there are at most $6\cdot22$ used pairs
within the preceding 22 points, by counting the triples created there.
Both bounds leave two disjoint pairs, since an intersecting family
of edges is a star or a triangle. In the first 22 additions we use
the original array throughout, after which we use the moving interval.
This keeps occurrences bounded. For each new point outside $C$ at
least one of its two triples avoids $C$ and lies in $A$, by the
intersection test when $C$ is empty. The point is added by modular
union. Thus $E\setminus C\in A$. The triples also connect the matroid,
so Lemma~\ref{I:ranktest} applies.
\end{proof}

\begin{lemma}\label{I:prescribe}
For all sufficiently large $n$, uniformly for $3\le r\le n/2$, there
are $O(rn)$ prescribed hyperplanes of sizes $r-1$ and $r$ such that
a rank-$r$ sparse paving matroid containing them exists and every
rank-$r$ paving matroid containing them has indispensable rank.
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:prescribe}
Fix $U$ of size $r-1$, let $W=E\setminus U$, and cover $U$ by disjoint
pairs, adding a single pair meeting one previous pair in one element
when $|U|$ is odd. For each pair $P$ write $T_P=U\setminus P$.
Use the construction of Lemma~\ref{I:grid} on $W\cup P$, placing
the two labels of $P$ at points that never appear together in a
prescribed line. Such a pair exists by bounded incidence. Label
the other points bijectively by $W$. For each prescribed line $L$
require the hyperplane
\[
                             T_P\cup L .
\]
These blocks for one $P$ share at most $r-2$ elements. Each contains
at most one point of $P$, so we may also prescribe $U$ as a hyperplane.

Label $W$ successively, choosing a uniform permutation at the current step. Write $N_0=|W|$. For each labelling there are $O(N_0)$ lines avoiding its distinguished pair and $O(1)$ meeting it. For two disjoint distinguished pairs the $T$ sets overlap in $r-5$ points. If $j$ of the two lines meet their respective pairs, a forbidden overlap needs at least $4-j$ common labels in $W$. The lines have bounded size, so the failure probability against one earlier labelling is
\[
                \sum_{j=0}^2 O(N_0^{2-j})\,O(N_0^{-(4-j)})
                         =O(N_0^{-2}).
\]
Meeting pairs reduce the required overlap by at most one, giving $O(N_0^{-1})$. At most one earlier pair meets the current pair and $O(N_0)$ are disjoint. The union bound is therefore $O(N_0^{-1})<1$, uniformly in the rank range. Complete by the uncovered $(r-1)$-sets as in Section~\ref{I:sec:count}.

Let $M$ be any paving matroid containing the blocks. For each $P$, contraction of $T_P$ is simple of rank three and the prescribed pairs and triples are lines, since the blocks are hyperplanes.

Suppose $E\notin A$ and $\varnothing\notin B$. Every $E-i$ and $E-i-j$ has full rank for large $n$. Indeed for each $i$ there is a prescribed block of size $r$ missing $i$. Use a pair $P$ containing $i$ if $i\in U$ and any pair otherwise, then take a triple avoiding $i$. A hyperplane containing $E-i-j$ would meet this block in at least $r-1$ elements and hence equal it, which is impossible since $n-2>r$. Thus at most one $E-i$ lies in $A$ by modular union.

On the interval $[T_P,E]$ the pinning test applies by Lemma~\ref{I:grid}. Hence either $T_P\in B$ or $E-i\in A$ and $T_P+i\in B$ for some $i$. In the absence of such a co-singleton all $T_P$ belong to $B$. They lie in the independent set $U$, so their successive intersections are modular and give $\varnothing\in B$. Otherwise let $i$ be the unique exception. Now $T_P+i\in B$ for every $P$, by upward closure in the first case. The set $U+i$ is independent since $U$ is an independent hyperplane, so intersecting gives $\{i\}\in B$. This proves \eqref{I:eq:pin}.

For example, at rank seven take $U=\{1,\ldots,6\}$ with pairs $12,34,56$. The three contracted sets are $3456,1256,1234$. Their intersection is empty. If the unique co-singleton in $A$ misses $i$, the three upper lifts in $B$ contain $i$, with intersection exactly $\{i\}$. All the intersections used in this step take place in a single independent set.

Finally $M$ is connected. Every contraction just used is connected by its triples. Elements in the same component of a contraction belong to the same component before contraction, since contraction respects direct sums. The sets $W\cup P$ overlap and cover $E$. Lemma~\ref{I:ranktest} proves indispensability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:allranks}]\phantomsection\label{I:pf:allranks}
Complement every argument and reverse the order on every auxiliary chain. The identity
\[
               r_{M^*}(X)=|X|-r_M(E)+r_M(E\setminus X)
\]
shows that indispensability is invariant under matroid duality. Constants and unary adjustments are allowed and other rank generators are replaced by their duals. Thus Lemma~\ref{I:prescribe} gives existence in the entire claimed range.

Fix a prescription and start from any labelled paving matroid of this rank. Record its hyperplanes of size at least $r$. Delete each recorded hyperplane sharing an $(r-1)$-set with any prescribed hyperplane, including $U$, insert the prescribed blocks and complete by uncovered $(r-1)$-sets. This gives a matroid covered by the lemma. Given the output, the fixed prescription and the deleted list recover the input exactly, by first removing the inserted blocks. The number of deletions is at most
\[
                        1+O(rn)\binom{r}{r-1}=O(nr^2),
\]
since each $(r-1)$-set belongs to only one input hyperplane.

For sparse paving input every deletion is an $r$-set. In a fixed order of the $(r-1)$-sets covered by the prescription record the extra element of the deleted set, or a null symbol. This takes $O(nr^2\log n)$ bits. The output is sparse paving. Passing to isomorphism classes costs at most $\log_2(n!)$ further bits. This gives the quantitative estimate for $I_{\rm sp}$, also above the middle rank by duality. The error is $o(N/n)$ uniformly, by considering $r=3,4,5$ separately and using $N\ge\binom n6$ thereafter up to the middle rank. Thus Theorem~\ref{I:uniform} proves all uniform equivalences, using
\[
 I_{\rm sp}(n,r)\le I_{\rm pav}(n,r)\le p(n,r)\le m(n,r).
\]
Summing over ranks preserves the conclusion for logarithms by taking a largest rank class. Indeed ranks and coranks at most two have logarithmic count $O(n\log n)$ and the middle rank already gives $\log s(n,\lfloor n/2\rfloor)\ge (\log 2)\binom n{\lfloor n/2\rfloor}/n$.

For general paving input at fixed rank the number of deletions is $O_r(n)$. If $l_i$ are the deleted sizes, then $\sum_i\binom{l_i}{r-1}\le\binom n{r-1}$. H\"older's inequality gives
\[
       \sum_i l_i\le O_r\big(n^{1-1/(r-1)}\big)
                   \left(\sum_i l_i^{r-1}\right)^{1/(r-1)}
                   =O_r\big(n^{2-1/(r-1)}\big).
\]
Thus recording the elements and separators costs $o(n^2)$ bits. Passing to isomorphism classes costs at most $\log_2(n!)$ more. The logarithms of the counts of labelled paving matroids and of all labelled matroids have the same stated asymptotic, by Kwan, Sah and Sawhney \cite[Theorems 1.1 and 1.2]{kss} for $r=3$ and van der Hofstad, Pendavingh and van der Pol \cite[Theorems 1.5 and 1.7]{hpp} for $r\ge4$. The losses leave the constants $c_r$ unchanged.

For sparse paving ranks use the partial Steiner system count in \cite{hpp}. More generally, the insertion argument transfers the estimates of Bennett and Frieze \cite[Theorems~2 and 3]{bf}. For $3\le r=o(\log n)$ it gives
\[
 \log I_{\rm sp}(n,r)=\frac{N}{n}(\log n+1-r+o(1)).
\]
For $4\le r=o(\sqrt{\log n}/\log\log n)$ the same expression holds for $\log I(n,r)$ and $\log I_{\rm pav}(n,r)$. For $I$ this also follows at the dual ranks by duality. The next corank estimate gives the formula for $I_{\rm pav}(n,n-r)$ throughout $3\le r=o(\log n)$.
\end{proof}

\begin{corollary}\label{I:cutoff}
For every sufficiently large $n$ the ranks $r$ admitting an $n$-element matroid that requires a term of arity $n$ are exactly $3\le r\le n-3$. At every other rank all matroid ranks admit integral binary expressions.
\end{corollary}
\begin{proof}\phantomsection\label{I:pf:cutoff}
Theorem~\ref{I:allranks} gives the lower bounds. For rank at most two ignore loops. Introduce a bit $y_C$ for each parallel class with $x_i\le y_C$ for $i\in C$. Minimizing
\[
                     r z+\sum_C y_C(1-z)
\]
over these bits and $z$ gives the number of hit classes capped at $r$. The implications may be priced at $r+1$. Duality gives the same conclusion for corank at most two.
\end{proof}

\subsection{Paving matroids at fixed corank}
Paving is asymmetric under duality. Although the leading logarithmic
estimates agree, the second term distinguishes rank three from corank
three even among indispensable ranks.

\begin{proposition}\label{I:asymmetry}
For $3\le u\le n/2$ put $N_u=\binom nu$. Then
\[
  0\le \log\frac{p(n,n-u)}{s(n,u)}
       \le C\frac{N_u u\log n}{n^3}.
\]
At each fixed corank $u\ge3$ the constant in Theorem~\ref{I:allranks}
for $I_{\rm pav}(n,n-u)$ is $e^{1-u}$. In particular, for
$\gamma=(2+\log c_3)/6>0$,
\[
 \frac{I_{\rm pav}(n,n-3)}{I(n,n-3)}
     =\exp\big(-(\gamma+o(1))n^2\big),\qquad
 \frac{p(n,n-3)}{m(n,n-3)}
     =\exp\big(-(\gamma+o(1))n^2\big).
\]
\end{proposition}
\begin{proof}\phantomsection\label{I:pf:asymmetry}
Dualize a paving matroid of corank $u$. In the resulting rank-$u$
matroid all hyperplanes have size at most $u$, since their complements
are cocircuits. Every set of nullity at least two must span. Otherwise
extend a basis of it to rank $u-1$, retaining all the other points,
to obtain at least $u+1$ points in a hyperplane.

The union of two distinct circuits has nullity at least two by
submodularity, since their intersection is independent. Thus their
union has at least $u+2$ points. In particular the circuits of size
$u$ form a stable set in the Johnson graph. For each smaller circuit
choose any containing $(u-1)$-set. The chosen sets share no
$(u-3)$-subset, so the number of smaller circuits is at most
\[
                 B=\frac{\binom n{u-3}}{\binom{u-1}2}
                  =\frac{2uN_u}{(n-u+1)(n-u+2)(n-u+3)}.
\]
Record these circuits as an unordered subfamily of at most $B$ members
of a universe of size at most $uN_u$. The binomial bound costs
$O(B\log n)$ bits. Together with the stable set this determines every
dependent $u$-set and hence the matroid. This proves the upper bound,
and the lower bound is duality for sparse paving matroids.

Apply Theorem~\ref{I:allranks} between the lower count $I_{\rm sp}(n,n-u)$
and the upper count $p(n,n-u)$. Both logarithms agree with $\log s(n,u)$
up to $o(N_u/n)$ at fixed $u$. For $u=3$, compare each logarithm with the corresponding
unrestricted count,
using duality and the rank-three constant of \cite{kss}.
\end{proof}

\section{Independent functions on the middle layer}

We next keep the number of arguments fixed and allow every function of
smaller arity. Extremality by itself only excludes decompositions by sums.
For comparison, Loho, Padrol and Poullot \cite[Theorem B]{lpp} give at
least $2^{2^{n-2}}$ ordinary extreme rays. Here we count functions that
remain indispensable in the presence of arbitrary auxiliary minimization.

\begin{maintheorem}\label{I:many}
For $n\to\infty$ there are at least
\[
 2^{(1-o(1))\binom n{\lfloor n/2\rfloor}}
\]
pairwise nonisomorphic integral polymatroids on $n$ elements such that
none is expressible from the others and all lower-arity submodular terms,
even in the closure of Boolean expressions.
\end{maintheorem}

\begin{proof}\phantomsection\label{I:pf:many}
Set $t=\lfloor n/2\rfloor$ and choose a family $\mathcal H$ of special
$t$-sets. Put
\[
 F(X)=\min(2|X|,2t)-\ind_{\{|X|=t,\ X\notin\mathcal H\}} .
\]
The successive increments are two, then one or two into level $t$,
zero or one out of it, and zero thereafter. For each $(t-2)$-set $T$
the function $F(T\cup X)-F(T)$ on $E\setminus T$ has the form
\eqref{I:eq:g}, with special pairs $ij$ given by $Tij\in\mathcal H$.
Assume each such graph satisfies case 3 of Proposition~\ref{I:graph}.

Suppose $E\notin A$ and $\varnothing\notin B$. At most one $E-i$ lies in
$A$ because two distinct such sets are modular. On the interval $[T,E]$
Lemma~\ref{I:lift} and the proposition give either $T\in B$ or some
$E-i\in A$ with $i\notin T$. If there is no such co-singleton in $A$,
every $T$ belongs to $B$. Intersecting pairs of $(t-2)$-sets differing
by one element gives all $(t-3)$-sets, and then successively all smaller
sets, contrary to $\varnothing\notin B$. These intersections are modular
since the union has size at most $t-1$. If $E-i\in A$, every $T$
containing $i$ belongs to $B$, and the same intersections give
$\{i\}\in B$. This proves elimination.

A normalized summand is additive up to level $t-1$ by the modular
equalities there. Its restriction after contraction of $T$ has zero
final marginals and is proportional to the corresponding four-valued
table. In particular all singleton values off $T$ agree, since their
increments over $T$ equal their singleton values. Any two points can
be avoided by $T$. The common singleton value fixes all the factors,
and the contractions now give proportionality on every larger set.
Thus an expression from the stated generators must use a term of full
scope after elimination. Every other generator has exactly $n$ slots,
so this use is a permutation. The singleton and final values force
equality after that permutation. Closedness follows as in
Theorem~\ref{I:order}, since the list at fixed $n$ is finite.

It remains to count the simultaneous choices. Choose the special $t$-sets
independently with probability $1/2$. In each link the ordinary graph
has independent fair edges. For any set of at most four vertices the
number of common neighbors is binomial with success probability at
least $1/16$ on at least $n-t-2$ trials. Except with probability
$e^{-\Omega(n)}$ it is linear in $n$. For a set of size at most two,
expose these incident edges first. Disjoint pairs among the common
neighbors now independently have probability $1/2$ of being special.
A union bound gives failure probability at most $p=e^{-cn}$ per link
for a fixed $c>0$ and all large $n$.

Two links can share a random bit only if their indexing sets differ
by at most two exchanges. Thus each event has at most $d=O(n^4)$
neighbors in the dependency graph. For completeness, conditional on
avoiding any list of other failures the probability of one failure
is at most $2p$. Induct on the list length, conditioning first on
the nonneighbors, which leave its probability unchanged. The probability
of then avoiding the neighbors is at least $(1-2p)^d\ge1/2$ by the
shorter conditional estimates. This proves the assertion and positivity
of all conditioning events by the chain rule. At least
\[
 \frac{2^{\binom nt}}{n!}\,(1-2p)^{\binom n{t-2}}
\]
nonisomorphic choices remain. Its binary logarithm is
$(1-o(1))\binom nt$.
\end{proof}
\section{The cost of approximation}\label{I:sec:cost}

Let $f$ be nonnegative with $f(\varnothing)=f(E)=0$. Write $D_k(f)$ for
the least $D\ge1$ such that some $g\in\subm_k$ satisfies
$f\le g\le Df$, taking infinity if necessary. This definition retains
the zero sets. In the graph case it permits arbitrarily many nonterminals.
The tight quadratic bound of Devanur et al.~\cite[Theorem 1.1]{dev} concerns
directed graphs on the original ground set.

\begin{maintheorem}\label{I:dist}
For even $m\ge2$ there is a submodular function on $n=2m$ elements,
equal to a binary matroid rank minus a modular function, for which
\[
 \frac{\lfloor m^2/4\rfloor}{(m-1)\lfloor k/2\rfloor}
 \ \le\ D_k(f)\ \le\
 2\left\lceil\frac{m}{\lfloor k/2\rfloor}\right\rceil+2
 \qquad (2\le k\le 2m).
\]
In particular $D_k(f)=\Theta(n/k)$ uniformly in this range.
\end{maintheorem}

The obstruction is a fractional cover of ordered pairs. The cover need
only separate visible variables. The proof extends it to the auxiliary
variables by directed distances.

\begin{lemma}\label{I:cover}
Suppose $g\in\subm_k$ is nonnegative and vanishes at both ends.
Fix $\varnothing\ne X\subsetneq E$. Let $S_j\subseteq E$ have weights
$\lambda_j\ge0$ such that for each $p\in X$ and $q\in E\setminus X$,
\[
 \sum_{j:p\in S_j,\ q\notin S_j}\lambda_j\ge1 .
\]
Then $g(X)\le\lfloor k/2\rfloor\sum_j\lambda_j g(S_j)$.
\end{lemma}
\begin{proof}\phantomsection\label{I:pf:cover}
First arrange that every term $h$ is nonnegative and zero at both ends.
Use the finite envelope from the proof of Theorem~\ref{I:arity}. Take
the least optimal extension of $\varnothing$ and greatest of $E$.
They bound every optimum by the meet and join argument of Lemma~\ref{I:lift}.
Pin their common coordinates. The full sum $H$ is nonnegative, with
$H(\varnothing)=H(V)=0$ on the remaining variables $V$.
Subtract each term's value at the empty set, whose sum is zero.

To adjust the terms by modular functions, consider a submodular
table $h$ with $h(\varnothing)=0$, let $B(h)$ be the convex hull of
the marginal vectors along all permutations, extended by zeros outside
its scope. Each vector $b$ satisfies $b(U)\le h(U)$ by diminishing
returns, where $b(U)=\sum_{i\in U} b_i$, and $b(V)=h(V)$.
Write $\widehat h(v)=\max_{b\in B(h)}b\cdot v$. Sorting $v$ in
decreasing order attains the maximum, by summation over successive
prefixes. Thus $\widehat H=\sum_h\widehat h$ and $B(H)=\sum_h B(h)$
by equality of support functions. As $H\ge0$ with zero ends, the
prefix formula gives $\widehat H(v)\ge0$ for every real $v$, hence
$0\in B(H)$ by separation. Choose $b_h\in B(h)$ summing to zero.
Subtract $b_h$ from each term. This gives the required normalization.

Choose optimal extensions $T_j$ of $S_j$. Put
\[
 d(p,q)=\sum_{j:p\in T_j,\ q\notin T_j}\lambda_j,\qquad
 v_p=\min\bigl(1,\min_{q\in E\setminus X}d(p,q)\bigr).
\]
The triangle inequality for $d$ gives $v_p-v_q\le d(p,q)$ on $V$,
and $v|_E=\ind_X$. For each normalized term the prefix formula becomes
\[
 \widehat h(u)=\int_{\mathbb R} h(\{p:u_p\ge s\})\,ds .
\]
It is nonnegative, invariant under constant shifts, subadditive by its
support formula, and submodular under coordinatewise meet and join by
the integral. Clipping below at zero can only decrease it.

Fix a term and choose a maximizing vector $b$ at $v$. For each $i$
with $b_i>0$, set
\[
 w^i_q=(v_i-d(i,q))_+ =
 \left(v_i-\sum_{j:i\in T_j}\lambda_j+
             \sum_{j:i\in T_j}\lambda_j\ind_{T_j}(q)\right)_+ .
\]
Then $w^i\le v$, with equality at $i$, and
$\widehat h(w^i)\le\sum_j\lambda_j h(T_j)$. Their maximum $w$ agrees
with $v$ on the positive support of $b$. Thus
\[
 \widehat h(v)=b\cdot v\le b\cdot w\le\widehat h(w)
 \le\sum_{i:b_i>0}\widehat h(w^i).
\]
The last step uses submodularity and nonnegativity. If $b=0$ the
claim is immediate. Apply the same argument to $h(V\setminus U)$,
$1-v$ and the complemented tests. The distance is transposed and
$-b$ is maximizing, by the integral formula or reversal of permutations.
This gives the same bound with the number of negative coordinates.
The smaller count is at most $\lfloor k/2\rfloor$.

Finally every threshold of $v$ at a level in $(0,1]$ extends $X$.
Integrating the sum gives $g(X)\le\sum_h\widehat h(v)$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:dist}]\phantomsection\label{I:pf:dist}
Take two sets $X=\{x_1,\ldots,x_m\}$ and $Y=\{y_1,\ldots,y_m\}$.
Let $M$ have zero diagonal and ones elsewhere over $\mathbb F_2$.
For $S\subseteq X\cup Y$ put $I=\{i:x_i\in S\}$ and
$J=\{j:y_j\notin S\}$, and set
\[
 f(S)=\operatorname{rank}_{\mathbb F_2}M[I,J].
\]
The row matroid of the stack of $M$ over the identity has rank on $S$
equal to $f(S)+|S\cap Y|$ by eliminating the selected identity rows.
This proves submodularity. Since $M^2$ is the identity for even $m$,
$f(X)=m$.

For a uniformly chosen $m/2$-subset $A$ of indices take
$S_A=\{x_i,y_i:i\in A\}$. Each test costs one, and separates
$x_i$ from $y_j$ for $i\ne j$ with probability
$\lfloor m^2/4\rfloor/(m(m-1))$. Multiply the distribution by the
reciprocal probability. Add each $\{x_i\}\cup(Y\setminus\{y_i\})$
with weight one. These diagonal tests cost zero. The lemma applied to
any $f\le g\le Df$ proves the lower bound.

For the upper bound partition the indices into $q=\lceil m/\lfloor k/2\rfloor\rceil$
blocks of size at most $\lfloor k/2\rfloor$. For each block $B$ include
the rank of $M[I\cap B,J\cap B]$ and the indicator that $I\cap B$
and $J\setminus B$ are both nonempty. The first is submodular by the
same matroid argument and has scope at most $k$. The second is the
minimum of $a(1-b)$ subject to $x_i\le a$ for $i\in B$ and $b\le y_j$
for $j\notin B$, on two fresh bits (using bits for membership).
The sum dominates $f$ by rank subadditivity, since the off-block
rectangle of each block of rows is all ones. When $f=0$ all these
terms vanish. Otherwise the sum is at most $|I\cap J|+2q$,
whereas $f\ge |I\cap J|-1$ by the rank-one perturbation of the
identity submatrix. This gives the claimed factor.
\end{proof}

The lower bound persists up to arbitrarily small loss if every nontrivial
cut must have positive value. Add $\varepsilon |S|(2m-|S|)$ to $f$.
The same finite list of tests has weighted cost tending to its original
cost, and the perturbation itself belongs to $\subm_2$, so the upper
bound persists as well.

\begin{theorem}\label{I:chaindist}
Allow the auxiliary variables in Lemma~\ref{I:cover} to range over
arbitrary chains, still counting each occurrence of a chain variable
as one argument. Then the inequality holds with factor $k$.
Consequently the optimal distortion on the family of Theorem~\ref{I:dist}
is still $\Theta(n/k)$ even for such expressions and their limits.
\end{theorem}
\begin{proof}\phantomsection\label{I:pf:chaindist}
By Lemma~\ref{I:chains} take finite chains, and encode them by thresholds.
Include the ordering implications and replace infinite values by finite
envelopes as before. To keep chosen optima ordered, choose the penalties
large enough that every inconsistent assignment lies strictly above
the visible minimum. There are finitely many assignments, and every
inconsistent one violates at least one hard implication. Every expanded
term still meets at most $k$ chains, counting a visible bit as one chain.
The pinning and modular normalization in Lemma~\ref{I:cover} preserve
this property, and the chosen lifts of all tests remain ordered.

Fix a normalized term and take one of its chains. Within that chain,
the sets of test indices $A_i=\{j:i\in T_j\}$ at the remaining
thresholds are nested. Order them as
$A_1\subseteq\cdots\subseteq A_l$, with $A_0=\varnothing$.
Set
\[
 c_i=v_i-\sum_{j\in A_i}\lambda_j,\qquad
 U_i=\sum_{j\in A_i\setminus A_{i-1}}\lambda_j\ind_{T_j}.
\]
The maximum of the vectors $w^i$ on this chain is
\[
 \max\left(0,\ \max_{1\le i\le l}
                  \left(c_i\boldsymbol{1}+\sum_{a=1}^i U_a\right)\right).
\]
Compute it backwards. Start with $c_l\boldsymbol{1}$, then add $U_l$,
clip below at $c_{l-1}$, add $U_{l-1}$, and continue. After adding
$U_1$, clip below at zero. Each clipping decreases or preserves
$\widehat h$, and each addition costs at most $\widehat h(U_i)$.
Since the differences of the $A_i$ are disjoint, the entire maximum
costs at most $\sum_j\lambda_j h(T_j)$.

Now take the maximum over the at most $k$ chains meeting the term.
It agrees with $v$ throughout the scope because $w^i_i=v_i$ and
$w^i\le v$. Submodularity and nonnegativity bound the cost by the
sum of the costs for the separate chains. Integration as before gives
the asserted factor. The same tests and Boolean upper construction
of Theorem~\ref{I:dist} finish the proof.
\end{proof}

\begin{research}\label{question-1}
For nonnegative submodular functions on $n$ elements vanishing at both
ends, is $\sup_f D_k(f)=O(n/k)$ uniformly for $2\le k\le n$?
The case $k=2$ allows an arbitrary directed network with auxiliary vertices.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{II}{Exact binary expressions on short chains}{unitII}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[II:#1]{Theorem~\ref*{II:#1}}}
\newcommand{\pglink}[1]{\hyperref[II:#1]{p.~\pageref*{II:#1}}}

\section{Ternary costs on chains}
For a product of finite chains, submodularity of a cost $f$ means
\[
 f(x)+f(y)\ge f(x\wedge y)+f(x\vee y),
\]
where meet and join are coordinatewise minimum and maximum. A binary
expression writes $f$ as a minimum over auxiliary variables of a finite
sum of submodular terms in at most two variables. We allow unary terms
and constants. A Boolean binary expression is a graph cut, since a
submodular table on two bits has a nonpositive product coefficient.

\v Zivn\'y \cite[pp.~116,119]{z} records an observation of Cohen and
Cooper for domain sizes $3,2,2$ and asks in Question~11 about $3,3,2$
and $3,3,3$. The two cases admit different constructions.

\begin{maintheorem}\label{II:ternary}
Every submodular cost on $A\times B\times\{0,1\}$, for arbitrary finite
chains $A,B$, and every submodular cost on $\{0,1,2\}^3$ has a binary
expression. The extra variables may be bits. Finite costs admit finite
terms, integer costs admit integer terms, and the statement extends to
costs taking the value $+\infty$.
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[II:grid]{One binary coordinate}&A flow on the grid gives binary expressions for arbitrary side lengths.&\pglink{pf:grid}\\
\hyperref[II:cube]{Three levels}&The mixed differences decompose into stars and paths on a cube, and a single cycle.&\pglink{pf:cube}\\
\hyperref[II:domain]{Forbidden tuples}&The finite constructions extend using only order constraints.&\pglink{pf:domain}\\
\hyperref[II:operations]{All arities}&A single comparator criterion works on every nontrivial finite chain.&\pglink{pf:operations}\\
\bottomrule\end{tabularx}
\end{center}

We work mainly with the reward $g=-f$, which is supermodular.
Thus the objective is to maximize a sum of binary supermodular rewards.
For finite tables supermodularity is equivalent to nonnegative adjacent
mixed second differences. Necessity uses a unit square. Conversely,
summing squares makes every one-step increment increasing in the other
variables, and summing those increments gives the lattice inequality.

Write $[x\ge i]$ for a threshold bit. Products of two increasing
one-variable functions with nonnegative coefficient are supermodular.
In particular an implication between thresholds, with a negative
penalty for violation, is a permitted reward. Thresholds can be used
directly in binary terms. If desired, a separate bit can be tied to a
threshold by both implications. In finite constructions choose each
penalty larger than the range of the unpenalized reward, whenever a
jointly feasible choice exists at every input. A bit can also be
implemented on a larger chain by penalizing all internal values.

\section{One binary coordinate}\label{II:sec:grid}

Take the first two chains to be $0,\ldots,a$ and $0,\ldots,b$.
For $w$ on their product write
\[
 \delta_{ij}w=w(i,j)-w(i-1,j)-w(i,j-1)+w(i-1,j-1)
 \quad(i,j\ge1).
\]
An upper set contains every point above any of its members.

\begin{lemma}\label{II:flow}
An increasing $w$ with $w(0,0)=0$ is a sum
$\sum_\nu \lambda_\nu \ind_{U_\nu}$ of upper-set indicators with positive
coefficients such that at each square all nonzero mixed differences of
the summands have the same sign. If $w$ is integral the coefficients
can be taken integral.
\end{lemma}
\begin{proof}\phantomsection\label{II:pf:flow}
Let $A_{ij}=w(i,j)-w(i-1,j)$ and $B_{ij}=w(i,j)-w(i,j-1)$.
At the square $(i,j)$ place a vertex with incoming flows $A_{i,j-1}$
from below and $B_{ij}$ from the right, and outgoing flows $A_{ij}$
above and $B_{i-1,j}$ to the left. The identity
\[
 A_{i,j-1}+B_{ij}=A_{ij}+B_{i-1,j}
\]
is conservation. Continue as much flow straight through as possible in
both directions. All residual flow at this square turns in one direction,
determined by $\delta_{ij}w=A_{ij}-A_{i,j-1}$. Decompose this routed
acyclic flow into weighted boundary-to-boundary paths by following
positive routes and subtracting bottlenecks. Integral data stay integral.

For each path assign unit increments to crossed grid edges and zero
elsewhere. Conservation says precisely that these increments integrate
to a well-defined potential with bottom-left value zero. It is increasing,
and its top-right value is one. Indeed the route along the left and top
boundaries counts its unique exit. Hence the potential is an upper-set
indicator. Its mixed difference is nonzero precisely at a turn, with
the prescribed sign. Summing the increments recovers $w$.
\end{proof}

\begin{theorem}\label{II:grid}
Theorem~\ref{II:ternary} holds for finite costs with a binary coordinate.
\end{theorem}
\begin{proof}\phantomsection\label{II:pf:grid}
Write $g(x,y,z)=g_0(x,y)+z w(x,y)$, where $z$ is the bit.
Supermodularity makes $w$ increasing. Subtract a unary term in $z$
to arrange $w(0,0)=0$. By Lemma~\ref{II:flow} consider one nonempty
upper set $U$ at a time. List its minimal corners $(i_\ell,j_\ell)$ in
increasing first coordinate and decreasing second coordinate. Put
\[
 P=\sum_\ell [x\ge i_\ell][y\ge j_\ell],\qquad
 Q=\sum_{\ell<\#\mathrm{corners}}[x\ge i_{\ell+1}][y\ge j_\ell].
\]
The active corners form an interval. Thus $Q=(P-1)_+$ and
$\ind_U=P-Q$. The mixed differences of $Q$ mark exactly the negative
mixed differences of $\ind_U$, with their signs reversed. Indeed each
product contributes a unit at its threshold pair if both indices are
positive, and the two lists of corners are disjoint.

The reward to remove for this upper set is
\[
 Q+z\ind_U=(P-1+z)_+ .
\]
Introduce bits $h_\ell$ and $b'$, require
$h_\ell\le[x\ge i_\ell], [y\ge j_\ell], b'$ and maximize
$\sum_\ell h_\ell-b'(1-z)$. With $b'=0$ this gives zero and with
$b'=1$ it gives $P-1+z$. These are permitted binary rewards.

After removing the weighted rewards the remainder is independent of $z$.
Its mixed difference is
\[
 \delta_{ij}g_0-\sum_\nu\lambda_\nu\delta_{ij}Q_\nu
 =\delta_{ij}g_0-(-\delta_{ij}w)_+\ge0
\]
because both slices are supermodular and the flow decomposition has no
cancellation. This remainder is itself a binary supermodular reward.
\end{proof}

\section{Three levels in every coordinate}
For $x,y,z\in\{0,1,2\}$ subtract a constant and unary terms so that
$g$ vanishes on the three axes. Its threshold expansion then consists
of pair and triple products. Write $t_{ijk}$ for the coefficient of
$[x\ge i][y\ge j][z\ge k]$, where $i,j,k\in\{1,2\}$. It is the adjacent
third difference. The coefficient of $[x\ge i][y\ge j]$ must be at least
\begin{equation}\label{II:eq:c}
 c(t_{ij1},t_{ij2}),\qquad c(u,v)=\max(0,-u,-u-v),
\end{equation}
by the three mixed differences at levels zero, one and two of $z$.
The same rule holds along each coordinate. Excess pair coefficients are
permitted binary rewards. Denote the remaining reward, with all twelve
pair coefficients minimal, by $G(t)$.

\begin{lemma}\label{II:split}
$G(t)$ is a nonnegative combination of $G(s)$ with $s$ taking values
$0,1,-1$. We can require that the nonzero entries of each $s$ be
connected by cube edges whose lower endpoint is positive and upper
endpoint negative. Integer $t$ gives integer coefficients.
\end{lemma}
\begin{proof}\phantomsection\label{II:pf:split}
Take level sets of the absolute entries, retaining signs, and weight
by successive differences of the levels. Along any two-entry line,
$c$ is additive in this decomposition. For $u\ge0,v<0$ this says that
the length of levels with only the negative entry present is
$(-u-v)_+$. For $u<0,v\ge0$ it is $-u$ independently of $v$.
For matching signs it follows by linearity in that orthant.
Now split each signed layer into components along the stated edges.
The only pair of nonzero unit signs for which $c$ fails to be additive
on separating the two entries is $(+1,-1)$, and these stay together.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 plus/.style={draw=MidnightBlue,fill=MidnightBlue!7,rounded corners=2pt,inner sep=4pt},
 minus/.style={draw=BurntOrange,fill=BurntOrange!9,rounded corners=2pt,inner sep=4pt}]
\foreach \i/\l in {0/112,1/121,2/211}{
 \draw[gray] (1.35,0)--(\i*1.35,1.65);
 \node[minus] at (\i*1.35,1.65){$-\l$};
}
\node[plus] at (1.35,0){$+111$};
\begin{scope}[xshift=5.9cm,yshift=.8cm]
\foreach \a in {90,30,-30,-90,-150,-210}{
\draw[gray] (\a:1.6cm)--(\a-60:1.6cm);}
\draw[MidnightBlue,very thick] (-30:1.6cm)--(-90:1.6cm)--(-150:1.6cm)--(-210:1.6cm);
\node[plus] at (90:1.6cm){$+112$};
\node[minus] at (30:1.6cm){$-122$};
\node[plus] at (-30:1.6cm){$+121$};
\node[minus] at (-90:1.6cm){$-221$};
\node[plus] at (-150:1.6cm){$+211$};
\node[minus] at (-210:1.6cm){$-212$};
\end{scope}
\begin{scope}[xshift=9.1cm]
\foreach \i/\l in {0/122,1/212,2/221}{
 \draw[gray] (1.35,1.65)--(\i*1.35,0);
 \node[plus] at (\i*1.35,0){$+\l$};}
\node[minus] at (1.35,1.65){$-222$};
\end{scope}
\end{tikzpicture}
\caption{The three possible pairs of adjacent levels. Each edge keeps
the cancellation in \eqref{II:eq:c} inside one component. The highlighted
path is the four-vertex case of Table~\ref{II:tab:forms}.}
\end{figure}

\begin{theorem}\label{II:cube}
Every finite ternary submodular cost on a three-element chain has a
binary expression, integral for integral data.
\end{theorem}
\begin{proof}\phantomsection\label{II:pf:cube}
At each edge the sum of the three indices increases by one from the
positive to the negative endpoint. Hence a component with an edge
uses two successive levels, giving a subgraph of one of the two stars
or of the middle hexagon in the figure. If one coordinate uses just
one threshold in the component, the pair coefficients involving its
unused threshold are zero by \eqref{II:eq:c}. The reward therefore factors
through a bit in that coordinate, and Theorem~\ref{II:grid} applies.

For a star to use all thresholds it must contain all leaves. A connected
induced part of the hexagon is a path or the full cycle. At most three
consecutive vertices leave some threshold unused. Four consecutive
vertices are equivalent under permutations of coordinates, and five
vertices are determined up to permutation by the sign of the missing
vertex. The remaining rewards are as follows.

\begin{table}[ht]
\centering\small
\caption{Minimal rewards on the six remaining components.
Write $S=x+y+z$, $Y=[y\ge1]$, $Z_i=[z\ge i]$.}\label{II:tab:forms}
\begin{tabular}{@{}lll@{}}
\toprule
Positive entries&Negative entries&$G(s)$\\\midrule
$111$&$112,121,211$&$(S-2)_+$\\
$122,212,221$&$222$&$(S-4)_+$\\
$121,211$&$212,221$&$\max(0,Y+Z_2-1,S-3)$\\
$121,211$&$122,212,221$&$(S+Z_2-3)_+$\\
$112,121,211$&$122,212$&$(S+Z_1-4)_+$\\
$112,121,211$&$122,212,221$&$(S-3)_+$\\
\bottomrule
\end{tabular}
\end{table}

To verify each row of the table at $(x,y,z)$, count
positive entries in the box $[1,x]\times[1,y]\times[1,z]$ and subtract
negative ones there. For each negative entry, add one for each of its
three projections lying within the corresponding two-dimensional box
unless the entry has a positive predecessor in the omitted direction.
For these six components no line contains two negative entries.
The rule follows from \eqref{II:eq:c}. For example, in the four-vertex
path the pair terms are
\[
 [x\ge2][z\ge2]+[y\ge1][z\ge2]+[x\ge2][y\ge2]
\]
after omitting canceled projections as prescribed by the rule.

For clarity, the following finite calculation verifies all entries.
The two sets $P,N$ are the first two columns of each row. Vectors are
compared coordinatewise and $\pi_j$ deletes coordinate $j$.
\[
\begin{aligned}
 &\text{For each row }(P,N,H)\text{ and each }a\in\{0,1,2\}^3,\\
 &\quad v\gets\sum_{p\in P}[p\le a]-\sum_{q\in N}[q\le a],\\
 &\quad\text{for }q\in N,\ j=1,2,3:\quad
 v\gets v+[\pi_j q\le\pi_j a]\,[q-e_j\notin P],\\
 &\quad\text{compare } v\text{ with }H(a).
\end{aligned}
\]
The sums of the 27 squared differences in row order are
$(0,0,0,0,0,0)$. Permuting the coordinates permutes the summands in the same verification. There are $3^8$ signed layers before symmetry reduction.

Each positive part $(A)_+$ in the table is $\max_{u\in\{0,1\}} uA$,
where $A$ is a constant plus a sum of increasing unary functions. For the
four-vertex path, put $A=Y+Z_2-1$, $B=S-3$. Then
\[
 \max(0,A,B)=\max_{1\ge u\ge v\ge0,\ u,v\in\{0,1\}}
                    \{uA+v(B-A)\}.
\]
Both $A$ and $B-A=x+(y-Y)+(z-Z_2)-2$ are increasing sums of unary
terms. Therefore this expression too uses only binary supermodular
rewards. Combining the components proves the theorem.
\end{proof}

\section{Forbidden tuples}

\begin{proposition}\label{II:domain}
On a finite product of chains, any binary expressibility result for
all finite submodular costs on that product extends to submodular costs
allowing $+\infty$, preserving integrality.
\end{proposition}
\begin{proof}\phantomsection\label{II:pf:domain}
The finite domain $D$ is closed under meet and join. If empty, a
constant suffices. Otherwise use integer coordinates for the chains.
For large $M$ the finite envelope
\[
 \widetilde f(x)=\min_{y\in D}\{f(y)+M\|x-y\|_1\}
\]
agrees with $f$ on $D$. It is submodular since each absolute difference
is submodular on two chains and the minimizing domain is a sublattice.
Take $M$ integral for integral data.

It remains to impose $D$. Encode each chain by its threshold string.
The resulting Boolean family is closed under union and intersection.
Pin the coordinates common to all strings and forbid those absent from
all. For each other coordinate require its presence to imply every
coordinate in the intersection of strings containing it. A string
satisfying these rules is the union of the bottom string and the
specified intersections for its present coordinates, so belongs to
the family. Pins and implications are unary or binary submodular hard
constraints on the original chains.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{II:ternary}]\phantomsection\label{II:pf:ternary}
Apply Theorems~\ref{II:grid} and \ref{II:cube} to the envelope and then
Proposition~\ref{II:domain}. All maxima of rewards become minima of costs
on negation.
\end{proof}

\section{Operations preserving every submodular cost}

We now let the number of coordinates vary. Questions~9 and 10 of
\cite{z} ask for the operations preserving submodularity. The algebraic
Galois theory of weighted clones \cite{cc} explains how the two
operations minimum and maximum generate the corresponding weightings.
We give a network description with a uniform bound on additional input
copies. In particular this distinguishes the formal addition of
inequalities from executing comparisons in sequence on available wires.

Fix $m\ge1$ and a nontrivial finite chain $D$. A fractional polymorphism
of a class of costs is a list of operations $g:D^m\to D$ with positive
rational weights $\lambda_g$ summing to $m$, such that, for every cost
in the class and every $m$ input rows $a_1,\ldots,a_m$,
\begin{equation}\label{II:eq:pol}
 \sum_g\lambda_g f(g(a_1,\ldots,a_m))\le\sum_{i=1}^m f(a_i).
\end{equation}
Operations act columnwise. Integer multiplicities give multimorphisms.
Let $L$ be the lattice of monotone Boolean functions on $m$ bits fixing
zero and one. Each has a unique interpretation as a lattice polynomial
on every chain, since its value at each threshold is its Boolean action
on the threshold bits. Equivalently use a maximum of minima over minimal
true sets. Denote the coordinate projections by $p_i$, point masses by
$\delta_u$, and set $N=|L|$.

\begin{maintheorem}\label{II:operations}
For finite chains $D$ of size at least two, the following are equivalent.
\begin{enumerate}
\item The list preserves every finite submodular cost on $D$ in every
arity.
\item It preserves every submodular cost on $D$, including forbidden tuples.
\item Its operations belong to $L$ in the above interpretation and
\begin{equation}\label{II:eq:cone}
 \sum_g\lambda_g\delta_g-\sum_i\delta_{p_i}
 =\sum_{\{u,v\}\subseteq L}c_{uv}
 (\delta_{u\wedge v}+\delta_{u\vee v}-\delta_u-\delta_v)
 \quad\text{for some }c_{uv}\in\mathbb Q_{\ge0}.
\end{equation}
\item For arbitrarily large integers $q$ and some $0\le r\le 2N^3$ there is a comparator
network starting with $q+r$ copies of each input. Its outputs are
$q\lambda_g$ copies of each specified operation and $r$ copies of
each order statistic of the $m$ inputs. A comparator replaces two
wires by their minimum and maximum. Free wire permutations are allowed.
\end{enumerate}
For fixed $m$, $r$ can be chosen independently of the list, and $q$
can be taken arbitrarily large through multiples of a fixed denominator.
\end{maintheorem}

\begin{proof}\phantomsection\label{II:pf:operations}
Suppose first that finite costs are preserved. Form a matrix with all
columns in $D^m$, so its rows are the truth tables of the projections.
Their closure under meet and join is precisely the set of tables $L$,
using the interpretation above. A submodular table $h$ on $L$ extends
to a finite submodular table on the ambient power by the envelope in
Proposition~\ref{II:domain}. In particular the distance to $L$ is a
nonnegative submodular cost vanishing on the projection rows. Applying
\eqref{II:eq:pol} forces each output to lie in $L$. Applying it to the
extensions of arbitrary $h$ shows that the left side of \eqref{II:eq:cone}
pairs nonpositively with every submodular table on $L$.
The polar of the finite system of submodularity inequalities gives
\eqref{II:eq:cone}, with a rational solution by rationality of the data.

Conversely evaluate the lattice polynomials on any input rows of
finite cost. All evaluated rows lie in the finite domain by meet and
join closure. The right side of \eqref{II:eq:cone} pairs nonpositively
with the resulting costs, proving the second assertion.

To execute \eqref{II:eq:cone}, clear denominators by $q$, and omit
comparisons with zero change. Write $a_j$ for the resulting integer
number of comparisons of type $j$, with $s\le\binom N2$ types.
We temporarily need a stock of wires of each type in $L$.
This stock can be made from $r$ copies of each projection. For each
$u\in L$ compute $2s+2$ copies using its maximum-of-minima expression
on fresh wires. A single expression uses a given projection at most
$2^m$ times, and in fact at most $N$ times. For the latter bound the
minimal true sets form an antichain, and its cardinality is at most
$N$ since each nonempty set gives a different conjunction in $L$.
Retain both outputs of every comparison, reserving the desired one.
Thus $(2s+2)N^2$ copies per projection would suffice.

Choose a solution of \eqref{II:eq:cone} with linearly independent nonzero
columns, deleting a dependence by decreasing coefficients up to the
first zero. All columns have coordinate sum zero, so $s\le N-1$ and
we can take $r=2N^3$ uniformly.

For each $j$ schedule its comparisons at the times
$1/a_j,2/a_j,\ldots,1$, resolving ties in any order. Just before any
comparison at time $\tau$, the number already executed of each type
differs from $\tau a_j$ by at most one. The change of any wire count
per comparison is at most two. The ideal counts, ignoring the stock,
are the convex interpolation between the $q$ copies of the projections
and the prescribed $q\lambda_g$ outputs. They are nonnegative.
Therefore the stock leaves at least two available wires of every
type at every required step. This proves that the formal sum can be
executed.

After the schedule the stock has exactly its original multiset of
operations. Sort all its wires by a fixed sorting network. On each
input the values in the stock have the same multiset as $r$ copies
of each original input, since each preparatory comparator preserved
that multiset. The sorted wires are therefore $r$ copies of each
order statistic. The schedule works for every common multiple of
the denominators.

Finally a network as in the fourth assertion gives the inequality
with the additional sorted outputs by submodularity at each comparison.
For a fixed finite table and fixed rows, divide this inequality by $q$.
The error is bounded by $2N^3m(\max f-\min f)/q$. Taking $q$ to
infinity gives \eqref{II:eq:pol}. This proves the first assertion.
\end{proof}

\begin{corollary}\label{II:distributive}
The same criterion holds on every nontrivial finite distributive lattice
with its lattice operations.
\end{corollary}
\begin{proof}\phantomsection\label{II:pf:distributive}
The ideal representation embeds it
as a sublattice of a Boolean cube, giving the same lattice polynomials
and the same extension by Hamming distance. Distinct polynomials remain
distinct on the two-element sublattice of bottom and top. In the network
statement the sorted outputs are interpreted by their lattice polynomials,
computed coordinatewise on the ideal bits.
\end{proof}

\begin{research}\label{question-2}
Does every ternary submodular cost on a product of three finite chains
admit a binary expression? Theorem~\ref{II:grid} leaves only products
with at least three values in every coordinate. For a longer third
coordinate the function in \eqref{II:eq:c} becomes the maximum of more
than three negative prefix sums, and splitting by absolute levels
can lose additivity.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{III}{Recognition of strictly submodular quartics}{unitIII}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[III:#1]{Theorem~\ref*{III:#1}}}
\newcommand{\pglink}[1]{\hyperref[III:#1]{p.~\pageref*{III:#1}}}

\section{The recognition problem}
A finite Boolean cost is a graph cut if it can be written
\begin{equation}\label{III:eq:quad}
 f(x)=\min_{y\in\{0,1\}^s}\left(c+\sum_i a_i z_i-
                       \sum_{i<j} b_{ij}z_i z_j\right),
 \qquad z=(x,y),\quad b_{ij}\ge0 .
\end{equation}
Indeed $b_{ij}z_i(1-z_j)$ is an arc cost and the linear terms can be
adjusted by arcs to fixed terminals and a constant. Integral coefficients
give integral capacities. We write $\cut$ for this cone at the arity in
question. Costs in $\cut$ are submodular, since the meet and join of
two optimal extensions are admissible at the corresponding visible inputs.

\v Zivn\'y, Cohen and Jeavons \cite[\S3.4]{zcj} asked for the complexity
of recognition in degree four. The distinction between four variables
and degree four is essential. In four variables they gave a finite list
of linear inequalities. In degree four we can use one of those inequalities
at exponentially many restrictions of a single polynomial.

\begin{maintheorem}\label{III:hard}
For integer multilinear polynomials of degree four, membership in $\cut$
is coNP-hard under polynomial many-one reductions. The inputs can be
normalized at zero, strictly increasing, and have every mixed second
difference at most $-1$. The reduction also gives a polynomial-length
decomposition into submodular costs of arity at most five. On the positive
instances of the reduction the cut can be integral.
\end{maintheorem}

For degree at most three, testing all second differences is polynomial,
since each is affine. Submodularity then suffices. Replace a negative
cubic $-uvw$ by $\min(0,2-u-v-w)$ and use
$uvw-uv-uw-vw=\min(0,1-u-v-w)$ for a positive cubic.
For each pair the sum of all positive cubic coefficients on it is
covered by its negative quadratic coefficient, by setting the corresponding
third variables to one and the others to zero. Thus the degree threshold
in Theorem~\ref{III:hard} is sharp unless $\mathrm P=\mathrm{NP}$.

\clearpage

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[III:slices]{Restrictions}&A common quadratic correction realizes all cut slices at once.&\pglink{pf:slices}\\
\hyperref[III:hard]{Quartic recognition}&Hardness even for one fixed obstruction added to a given network (also \pglink{pf:onebad}).&\pglink{pf:hard}\\
\hyperref[III:four]{Four variables}&A prescribed difference of row counts characterizes complete separating operations.&\pglink{pf:four}\\
\hyperref[III:oracle]{Value queries}&The optimal leading constant is $1-2\eta$ at error $\eta$, even with strict promises.&\pglink{pf:oracle}\\
\hyperref[III:dual]{Minimum size}&The least number of added monotone functions passing a comparison of laws.&\pglink{pf:dual}\\
\hyperref[III:anchor]{Undirected networks}&Two extra terminals realize the directed cone as a projected face, with at most $n$ extra hidden bits.&\pglink{pf:anchor}\\
\hyperref[III:symmetric]{Holographic entropy}&Degree-six hardness and optimal query complexity in the graph model.&\pglink{pf:symmetric}\\
\hyperref[III:lines]{Rank three}&The fewest positive evaluations equal the fewest lines violating flatness.&\pglink{pf:lines}\\
\hyperref[III:wheel]{Excluded minors}&Wheels require arbitrarily many different inputs in a cut inequality.&\pglink{pf:wheel}\\
\hyperref[III:smalltests]{Bounded tests}&Hardness persists after every valid inequality of bounded positive support.&\pglink{pf:smalltests}\\
\bottomrule\end{tabularx}
\end{center}

\section{Combining prescribed restrictions}

Write the variables as $x_1,\ldots,x_d$ and $t_1,\ldots,t_m$ and put
\[
 R(x,t)=\sum_{i,j}x_i t_j+\sum_{j<\ell}t_j t_\ell.
\]
An inequality describing a face of $\cut$ will have to survive all
restrictions $t=a$. The next statement makes these the only obstructions
once coefficients on the pairs of $R$ may be decreased.

\begin{theorem}\label{III:slices}
For a finite table $h(x,t)$, the following conditions are equivalent.
\begin{enumerate}
\item Every slice $h(\cdot,a)$ belongs to $\cut$.
\item $h-BR$ belongs to $\cut$ for some real $B$.
\item $h-BR$ belongs to $\cut$ for all sufficiently large $B$.
\end{enumerate}
The equivalence holds with integral expressions and integral $B$ for
integer tables.
\end{theorem}
\begin{proof}\phantomsection\label{III:pf:slices}
Restriction leaves $R$ affine in $x$. Conversely write each slice as a
minimum of $Q_a(x,y^a)$ as in \eqref{III:eq:quad}, using disjoint hidden
variables. Replace each visible product $-b x_i x_j$ by
$b\min(0,1-x_i-x_j)$, so that for fixed $y^a$ the expression is affine
in $x$. Number the selector vectors by $N(t)=\sum_{j=1}^m2^{j-1}t_j$.
Choose $M$ larger than the range of every $Q_a$ and form
\[
 G(x,t)=\sum_a \min_{y^a}
 \left(Q_a(x,y^a)+M\bigl(N(a)-N(t)\bigr)\sum_\ell y^a_\ell\right).
\]
All new interactions are nonpositive. For $N(t)<N(a)$ the unique
minimizing vector in this block is all zero, and for $N(t)>N(a)$ it is
all one. At equality the block returns the prescribed slice.
Hence $h-G$ is affine in $x$ for every $t$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.85cm,y=.67cm,font=\small]
\foreach \i in {0,1,2,3,4,5,6,7}{
 \node at (\i,1) {$\i$};
 \foreach \j in {0,1,2,3}{
  \pgfmathtruncatemacro{\a}{\j+2}
  \ifnum\i=\a
    \fill[MidnightBlue] (\i-.47,-\j-.44) rectangle (\i+.47,-\j+.44);
    \node[white] at (\i,-\j){$h_{\a}$};
  \else\ifnum\i<\a
    \fill[MidnightBlue!8](\i-.47,-\j-.44) rectangle (\i+.47,-\j+.44);
    \node at (\i,-\j){$0$};
  \else
    \fill[BurntOrange!16](\i-.47,-\j-.44) rectangle (\i+.47,-\j+.44);
    \node at (\i,-\j){$1$};
  \fi\fi
 }
}
\node[anchor=east] at (-.65,1){$N(t)$};
\foreach \j in {0,1,2,3}{\pgfmathtruncatemacro{\a}{\j+2}
 \node[anchor=east] at (-.65,-\j){$N(a)=\a$};}
\node[anchor=west,align=left,text width=4.1cm] at (8.2,-1.3)
{In column $4$ the block with code $4$ is free to optimize. All other blocks have fixed bits, so their sum is affine in $x$.};
\end{tikzpicture}
\caption{Four of eight blocks for three selectors. The entries $0$ and $1$
specify the entire hidden vector in a block. The dark entry denotes the
slice value $h_a(x)=h(x,a)$.}
\end{figure}

Each nonlinear monomial of $h-G$ therefore has all its pairs in $R$.
A product on a set $D$ with negative sign is
$\min(0,|D|-1-\sum_{i\in D}z_i)$. A positive product minus the sum
of its pair products is concave in the number of ones. Indeed the
successive slopes of $-\binom{s}{2}$ decrease by one, and the product
only raises the last slope by one. Any such concave table is affine
plus a nonnegative combination of $\min(0,j-s)$, by taking successive
drops of slope. Thus the sum of the positive nonlinear coefficients of
$h-G$ suffices as $B$. All operations preserve integrality.
\end{proof}

\section{A strict submodularity promise}

\begin{proof}[Proof of Theorem~\ref{III:hard}]\phantomsection\label{III:pf:hard}
Use a 3-uniform hypergraph on $m$ vertices with $q$ edges. Deciding
whether there is a two-coloring without a monochromatic edge is NP-complete
even under additional restrictions \cite{ddd}. On its color bits set
\[
 p(t)=\sum_{\{a,b,c\}}\left(1-t_a-t_b-t_c+
                   t_at_b+t_at_c+t_bt_c\right).
\]
Each summand is the indicator of a monochromatic edge. On four further
bits write $x_D=\prod_{i\in D}x_i$, $P=\sum_{i<j}x_i x_j$, and put
\[
 u=2\sum_i x_i-P+x_1x_2+x_{134}+x_{234}-x_{1234},
 \qquad h=4u-(1+3p)P .
\]
The values of $u$ are zero on the empty set, two on singletons, three
on pairs other than $12$, and four elsewhere. Its increments decrease
under inclusion. Hence on all data pairs the second differences of
$h$ are at most $-1$.

If $p=0$ on some slice, the coefficients on that slice satisfy
\[
 a_{34}+a_{12}+a_{134}+a_{234}=-5-1+4+4=2.
\]
The separation condition of \cite[Definition 21 and Theorem 22]{zcj}
requires this sum to be nonpositive for every four-variable cut. Thus
$h-BR$ fails for every $B$. If $p\ge1$ on every slice, the coefficient
on $34$ is at most $-8$ and the remaining pairs have coefficients at
most $-4$. The two positive cubics can both use the formula from the
introduction, with four units on each incident pair per cubic. The
remaining nonlinear terms are negative products. Theorem~\ref{III:slices}
now applies.

We give an explicit polynomial-bit choice that also proves the assertions
about the input format. Set
\[
 L=1000(q+1),\qquad M=3L,\qquad B=2^{10m+20}L.
\]
Each favorable slice uses at most nine bits in the proof above, one per
positive cubic, one for the negative quartic and at most six for pair
products. The absolute value before minimization is at most $L$,
by bounding the unary part by $32$, both cubic formulas by $16$ in
total, the quartic formula by $12$ and the pair formulas by $6(5+3q)$.
Thus $\|G\|_\infty\le 2^m(L+27L2^m)$ and $\|h-G\|_\infty\le32L4^m$.
A table on $m+4$ bits has sum of absolute multilinear coefficients at
most $3^{m+4}$ times its sup norm by inclusion-exclusion. The stated $B$
exceeds the resulting bound.

For either type of instance keep $4u-P$ as one submodular table.
For each edge $e$ and data pair $ij$ take $-3p_e(t)x_ix_j$, where
$p_e$ is its monochromatic indicator. Its second difference on $ij$
is nonpositive. On every other pair of its five variables the second
difference is at most six, since its values are zero and $-3$.
Subtract six times each such other pair within this term. These charges
use at most $36q$ on any pair of $R$. The remaining negative pair
terms give strictness. Finally the constant term is already zero and
adding to each variable a coefficient exceeding the sum of absolute
coefficients makes the polynomial strictly increasing. This preserves
both membership and nonmembership. All coefficients have polynomial bit
length and no list of slices has to be produced by the reduction.
\end{proof}

Thus Question~8 in \cite{z} has a hardness answer even with a promise
independent of recognizing submodularity. On the displayed family indexed
by hypergraphs the decision is coNP-complete, since a coloring certifies
failure. The classification of all quartics would additionally require
an upper bound for general inputs.

\begin{corollary}\label{III:onebad}
Fix the four-bit cost $w=4u-P$ from Theorem~\ref{III:hard}. Given a graph
cut by its network, deciding whether adding $w$ on four specified terminals
gives a graph cut is coNP-hard. It suffices to allow a network of size
linear in the number of edges and vertices of the hypergraph, apart
from a quadratic set of visible pair terms.
\end{corollary}
\begin{proof}\phantomsection\label{III:pf:onebad}
For each hyperedge $e$ and data pair $ij$, the term
$-3p_e(t)x_ix_j$ has cut slices on $i,j$ at every fixed setting of its
three selectors. By Theorem~\ref{III:slices} it is a cut after subtracting
$B_0$ times the sum of the nine pairs of its five variables meeting a
selector. One can take $B_0=2^{40}$ uniformly. Indeed use
$3\min(0,1-x_i-x_j)$ for each nonzero slice, $M=10$ and at most eight
blocks. The residual sup norm is below $600$ and its coefficient sum
in absolute value is below $600\cdot3^5$. The construction is integral
and has constant size per term. The total spent at any pair is at most
$6qB_0$. Increase $B$ in Theorem~\ref{III:hard} by $6qB_0$ and include the
remaining negative pairs and the final unary adjustments in the network.
The reduction now has the claimed form. Finally $w$ itself fails the
four-variable test by two units.
\end{proof}

In particular the difficulty persists for an explicit representation that
permits efficient minimization after arbitrary unary perturbations. One
can try the sixteen assignments to the distinguished bits and solve one
minimum cut per assignment.

\section{Which operations separate four-variable costs?}

A Boolean multimorphism on $m$ rows applies one map
$T:\{0,1\}^m\to\{0,1\}^m$ to each column of an input matrix.
It preserves a cost if the sum of costs of the output rows never
exceeds the input sum. To preserve every binary submodular cost it
is necessary and sufficient that $T$ preserve weight and be monotone.
Indeed both signs of unary costs force weight preservation, and the
penalty $x(1-y)$ forces monotonicity on comparable columns.
Sufficiency follows from Lemma~\ref{III:balance} below or directly by
applying monotonicity to the intersection of two columns.

There are two possible separation requirements in Question~5 of
\cite{z}. One asks to reject some four-variable submodular table.
The other asks for a complete test among such tables. Both have
criteria on just four columns. Denote by $d_S$ the output multiplicity
of row $S$ minus its input multiplicity for those columns. Here $12$
stands for $\{1,2\}$, and so on.

\begin{theorem}\label{III:four}
Let $T$ be monotone and weight preserving.
\begin{enumerate}
\item It rejects some four-variable submodular cost precisely when some
four columns and some pair $ij$ satisfy
$d_{ij}>d_{\varnothing}+d_{1234}$.
\item It rejects every four-variable submodular cost outside $\cut$
precisely when for some four ordered columns and some integer $b>0$,
the nonzero differences are exactly
\[
 \begin{array}{c|rrrrr}
 d_S=b&1&2&34&123&124\\
 d_S=-b&12&13&14&23&24 .
 \end{array}
\]
Thus a single complete test requires at least five rows, with equality
attained.
\end{enumerate}
\end{theorem}
\begin{proof}\phantomsection\label{III:pf:four}
By the four-variable generation theorem of Promislow and Young as
stated in \cite[after Corollary 19]{zcj}, the cone is generated modulo
affine costs by cuts and six tables
$\ind_{ij}-\ind_{\varnothing}-\ind_{1234}$, where here $\ind_S$ denotes
the table supported at the single input $S$. This gives the first claim.

For the second, the displayed signed table paired with a cost gives $b$
times $a_{12}+a_{34}+a_{123}+a_{124}$ by multilinear inversion.
Permuting the columns gives all six inequalities in
\cite[Theorem 22]{zcj}, proving sufficiency. Conversely the inequality
with central pair $12$ has a relative interior point on its equality
hyperplane at which every other defining inequality is strict. Indeed
take $u-P/2$ from the preceding proof and interchange the pairs $12$
and $34$. The second differences are strictly negative, and the other
five separation sums are strictly negative. A complete test gives only
finitely many linear inequalities from its four-column inputs. At least
one nonzero inequality must be tight at this point, since a neighborhood
otherwise passes the test. It vanishes along the hyperplane, by moving
in both directions there. The orientation forces a positive multiple,
integral by the unit entries. The negative entries require at least
five input rows. The operation of \cite[Theorem 16]{zcj} attains five.
\end{proof}

\section{Recognition from values}

\begin{maintheorem}\label{III:oracle}
Let $b=\lfloor n/4\rfloor$ and $n\ge4$. On the promise of normalized
strictly increasing, strictly submodular integer tables with values
$O(n^2)$, deterministic recognition from a value oracle requires at least
\[
 N_n=2^n\bigl(1-(3/8)^b\bigr)
\]
queries on one cut. Randomized algorithms with error at most
$\eta<1/2$ on each input require at least $(1-2\eta)N_n$ expected
queries on the same cut. The positive input has an integral realization
with $O(n)$ hidden bits. Each negative input differs from it by one unit
at a single set.
\end{maintheorem}
\begin{proof}\phantomsection\label{III:pf:oracle}
Take $b$ disjoint four-bit blocks and leave the remaining bits as
singletons. On each four-bit block put $4u-2P$, in the notation of
Theorem~\ref{III:hard}. This is an integral cut with six
hidden bits. Put $H_D=(\sum_{i\in D}x_i-1)_+$. Direct expansion gives
\[
 2u-P=4\sum_i x_i-H_{1234}-H_{134}-H_{234}
            -x_{123}-x_{124}-x_{1234}-(x_1+x_2)(x_3+x_4).
\]
Each of the three hinges and three higher products uses one bit. The mixed differences
of $4u-2P$ are at most $-2$, and the separation sum with central
pair $34$ is zero.

Add $-2x_ix_j$ for every pair in different blocks and a unary
coefficient $2n+10$ at each position. Since $u$ is increasing and
the pair penalties total at most $2(n-1)$ per increment, the full
table $f_0$ has value zero at zero, first differences at least two
and second differences at most $-2$.

Fix all coordinates outside any given block. The remaining cost differs
from the block table by an affine function. Its tight separation
functional is supported at ten of the sixteen inputs with coefficients
$\pm1$, as computed in Theorem~\ref{III:four}. At any full input $S$ falling
in that support in at least one block, change just $f_0(S)$ by the
sign of that coefficient. The selected restriction now violates the
separation inequality. No modification touches the empty set, and the
strict promises survive. There are $2^{n-4b}6^b$ full inputs missing
the support in every block.

For each of the other $N_n$ inputs couple a run on the modified table
with a run on $f_0$ using identical random bits. The decisions can
differ only if the run on $f_0$ queries the modified entry. Their
acceptance probabilities differ by at least $1-2\eta$. Sum these
query probabilities over the distinct entries. The deterministic bound
is the case $\eta=0$.
\end{proof}

The trivial upper bound is $2^n$, using any finite recognition test
after reading the table. Thus deterministic query complexity is
$(1-o(1))2^n$. For fixed $0<\eta<1/2$ one may guess a fair bit with
probability $2\eta$ and otherwise read the entire table. This gives
the matching leading constant for worst-case expected queries.

\begin{research}\label{question-3}
Is recognition of graph-cut representability for explicitly given Boolean quartics coNP-complete under the strict monotonicity and strict submodularity promises? In particular, can nonrepresentability always be certified in polynomial bit length in the dense coefficient list?
\end{research}

\section{Minimum size by comparison of probability laws}

The next criterion deals with tables of arbitrary arity. It separates
the choice of vertices from the choice of weights. Write $\mathcal V$
for the nonconstant monotone Boolean functions of $n$ bits. For a
subfamily $V$ containing all coordinate projections let
$\ell(x)=(v(x))_{v\in V}$, and let $\pi$ restrict a vector in $\{0,1\}^V$
to its projection coordinates. Given a law $P$ on the input cube and
a law $Q$ on $\{0,1\}^V$, use $X\sim P$, $Z\sim Q$.

\begin{maintheorem}\label{III:dual}
The least number of auxiliary bits in \eqref{III:eq:quad} is
\[
 \min_V (|V|-n)
\]
over families satisfying the following implication for every $P,Q$,
with empty minimum interpreted as infinity.
\begin{equation}\label{III:eq:law}
 \left.
 \begin{aligned}
  \mathbb E Z_v &=\mathbb E v(X) &&(v\in V),\\
  \mathbb E Z_vZ_w &\ge \mathbb E v(X)w(X) &&(v,w\in V)
 \end{aligned}\right\}
 \quad\Longrightarrow\quad
 \mathbb E f(\pi Z)\le\mathbb E f(X).
\end{equation}
In particular taking $V=\mathcal V$ characterizes the entire cut cone.
For undirected terminal cuts with $f(0)=f(1)=0$, replace both moment
conditions by
$\Pr(Z_v\ne Z_w)\le\Pr(v(X)\ne w(X))$ for all pairs. The minimum then
counts nonterminals in a smallest undirected realization.
\end{maintheorem}
\begin{proof}\phantomsection\label{III:pf:dual}
For each input choose the least optimal extension. It exists since optimal
extensions are closed under meet, and it is monotone by applying meet
and join to comparable inputs. Fix constant coordinates and identify
equal columns, retaining a chosen minimum everywhere. In the undirected
case the only possible constant under the least choice is zero, since
the empty set is optimal at zero. Such vertices belong to components
disjoint from the terminals, as the least side at the full terminal set
contains all positive-edge components meeting terminals. Discard them.
Conversely a cost on $V$ attaining the specified minima at $\ell(x)$
realizes the claimed size.

For fixed $V$ write $F(z)=f(\pi z)$. Seek a quadratic $q$ of the
permitted form with $q(z)\ge F(z)$ everywhere and equality at the lifts.
If it exists then $\mathbb E F(Z)\le\mathbb E q(Z)\le
\mathbb E q(\ell(X))=\mathbb E f(X)$ under the moment conditions.
Conversely the feasible $F$ form the sum of the cone of such quadratics
and the cone of nonpositive tables vanishing on the lifts. This is a
closed polyhedral cone. A separating vector with positive pairing
against $F$ has nonnegative entries off the lifts, total zero, zero
first moments and nonnegative pair moments. Its positive and negative
parts, normalized by their common mass, give $Q$ and the lift of $P$
violating \eqref{III:eq:law}.

For undirected graphs the quadratic generators are the disagreements,
with nonnegative coefficients. The same separation gives nonpositive
disagreement moments. The total mass can be balanced at the all-zero
lift without changing any of these moments or the pairing with $F$.
Finally, adding unused coordinates preserves feasibility, giving the
full-family assertion.
\end{proof}

This formula allows a new graph for every candidate size. The full list
of monotone functions gives the familiar large bound by contraction
\cite{krtv}. The comparison condition also tests whether many of these
functions can be discarded while changing the capacities.

\section{An undirected face and two additional terminals}

Let $\mathcal U_N$ be the cone of undirected minimum terminal cut tables
on $N$ labeled terminals. A table is symmetric under complement and
vanishes at both constant inputs. Equivalently, on taking one terminal
as purifier, this is the graph model of the holographic entropy cone
on $N-1$ parties \cite[Theorem 5]{bao}. Write $a(f)$ and $b(F)$ for the
minimum numbers of auxiliary bits in \eqref{III:eq:quad} and nonterminals
in an undirected realization, respectively. Denote the maxima over
representable tables of arity $n$ by $a_n,b_n$. They are finite by
Theorem~\ref{III:dual}.

For a Boolean table $f$ introduce two more terminal bits $p,q$ and set
\begin{align}
 D(x,p,q)&=|p-q|+\sum_{i=1}^n (|x_i-p|+|x_i-q|),\notag\\
 F_B(x,p,q)&=p(1-q)f(x)+(1-p)q f(1-x)+B D(x,p,q).
 \label{III:eq:anchors}
\end{align}
\begin{maintheorem}\label{III:anchor}
The condition that $F(x,0,0)$ be modular defines an exposed face of
$\mathcal U_{n+2}$. Its restriction $F\mapsto F(\cdot,1,0)$, modulo
affine functions, has image precisely the directed graph-cut cone
modulo affine functions. This face has dimension $2^n+n$.

More precisely, $F_B$ belongs to $\mathcal U_{n+2}$ for some $B$ if
and only if $f\in\cut$. In that case for all sufficiently large $B$,
\[
 a(f)\le b(F_B)\le a(f)+n .
\]
Consequently
\[
 a_n\le \max_{f\in\cut}\min_{B:F_B\in\mathcal U_{n+2}} b(F_B)
       \le \min\{a_n+n,b_{n+2}\}.
\]
In particular a singly exponential upper bound for undirected
mimicking networks implies one for directed cuts.
\end{maintheorem}

\begin{proof}\phantomsection\label{III:pf:anchor}
Modularity is simultaneous equality in the elementary submodular
inequalities of the indicated restriction. Their nonnegative slacks
sum to an exposing functional. Pinning $p=1,q=0$ in an undirected
realization gives a directed expression with the same hidden vertices,
and $D(x,1,0)=n+1$. This proves necessity and the first size bound.

Start from any quadratic realization of $f$. Write $W$ for one plus
the sum of absolute coefficients, including the constant. Remove products
between visible variables by copying each visible variable at most once.
In a product with two visible endpoints replace one endpoint by its copy,
and add $3W$ times the disagreement between each copy and its original.
An optimal assignment must respect all copies, since the range of the
unpenalized cost is less than $2W$. Treat the copies as hidden.

Use $-buv=(b/2)(|u-v|-u-v)$. Realize a positive unary coefficient
by an edge to $q$, a negative one by an edge to $p$, ignoring the
additive constant for the moment. There are no edges between visible
$x$-vertices. For each hidden vertex add equal weights to $p$ and $q$,
each equal to one plus its current weighted degree before these additions.
When the terminals differ, these new edges contribute a constant.
When the terminals agree, every optimum puts all hidden vertices on
their common side, since moving even one misaligned vertex improves
the cost regardless of its neighbors.

The split $p=1,q=0$ now gives $f(x)+C$ for a constant $C$, and the
split $p=q=0$ gives $\sum_i d_i x_i$ with $d_i\ge0$. The other two
cases are determined by complement. Add weight $B-d_i/2$ from $x_i$
to each of $p,q$, and weight $B+\sum_i d_i/2-C$ between $p,q$.
These weights are nonnegative for large $B$. This gives exactly
\eqref{III:eq:anchors}. If the starting expression has $s$ hidden bits,
$B=100(n+s+1)W$ already suffices. Indeed copying adds at most $3nW$
in disagreement weights. Before adding the equal edges, the total edge
weight is at most $(3n+3)W$ and the absolute discarded constant at most
$3W$. The sum of the added weights on one side is at most $s+n$ plus
twice the preceding total weight. These bounds dominate $|C|$ and
each $d_i$ after addition with the stated choice of $B$.

The dimension is at most $2^n+n$ by the two specified slices. The
linear span contains $D$ and hence every split table with zero unsplit
slice, since graph cuts span all Boolean tables by the negative
monomial formula. Edges from $x_i$ to $q$ supply $n$ independent
unsplit coordinates. Choosing a smallest expression for $f$ gives the
two extremal comparisons.
\end{proof}

\begin{theorem}\label{III:symmetric}
Recognition in $\mathcal U_N$ is coNP-hard even for symmetric
nonnegative integer submodular polynomials of degree at most six
vanishing at the two constant inputs. With value access to arbitrary
tables under these promises, apart from the degree bound, the optimal
worst-case expected query count at fixed error $0\le\eta<1/2$ is
$(1-2\eta)(2^{N-1}-1)$ for $N\ge4$.
\end{theorem}
\begin{proof}\phantomsection\label{III:pf:symmetric}
Apply \eqref{III:eq:anchors} to the polynomial $f$ of Theorem~\ref{III:hard}.
The degree increases by at most two. For each fixed setting of $p,q$
the table is submodular in $x$, since complementation preserves
submodularity. Each pair involving $p$ or $q$ has mixed difference
$-2B$ from the correction, so $B>2\|f\|_\infty$ suffices for
submodularity. Symmetry and the zero endpoints now give nonnegativity.

The reduction must choose $B$ with polynomial bit length before deciding representability. Let $n=m+4$, and denote the
correction coefficient in the proof of Theorem~\ref{III:hard} by $B_1$.
Use its original value $2^{10m+20}L$ and choose the final common unary
coefficient as one plus the sum of absolute coefficients before the
unary adjustment. In a positive instance the gated sum has at most
$9\cdot2^m$ bits. Its coefficient norm is at most
$2^m(10L+54L2^m)$ by the explicit slice formulas. The residual has
coefficient norm at most $B_1$ before correction. For each monomial
the concave expansion uses at most $n$ bits, and at most
$10(n+1)^3$ times its absolute coefficient in coefficient norm,
including its pair charges. There are at most $2^n$ such monomials.
The remaining pair correction costs at most $n^2B_1$ in norm and the
unary adjustment costs at most $n(1+L+n^2B_1)$. Thus the number of
bits, the coefficient norm plus one and $\|f\|_\infty$ are each at
most $J=2^{4n+12}(B_1+1)$, with the table bound valid in both cases.
Taking $B=100(n+J+1)J$ works by Theorem~\ref{III:anchor}. The expression
\eqref{III:eq:anchors} expands in polynomial time.

Moreover every monogamy inequality displayed below holds on these
inputs, regardless of the coloring. The correction is a sum of edge
terms, which give equality. When the two added terminals are in the
same group, the remainder gives zero throughout. When separated,
name their groups $A,B$ respectively. Writing $A_0,C_0,D_0$ for the
data and selector coordinates of the three indicated groups, the
remaining inequality is precisely
\[
 f(A_0 C_0)+f(A_0 D_0)\ge f(A_0)+f(A_0 C_0 D_0).
\]

For queries we can use a different tight inequality. For every
partition into four nonempty groups $A,B,C,D$, undirected cuts obey
the monogamy inequality
\[
 F(AB)+F(AC)+F(AD)\ge F(A)+F(B)+F(C)+F(D).
\]
Indeed take three minimizing sides on the left. The four terminal
groups have distinct odd-parity three-bit labels. Map these to the
four unit vectors and all even labels to zero. This map contracts
Hamming distance since adjacent labels map to adjacent vectors.
The four new sides give the inequality by edge counting.

Start with the unit complete graph on the terminals, with no hidden
vertices. Every such inequality is tight by counting individual edges.
Every nontrivial complement pair of inputs occurs in one of the seven
places in some partition, since a singleton side can be a single
group and two sides of size at least two can both be split. Change
both values by one in the direction violating that inequality.
Every elementary square originally has slack two and contains at
most one changed vertex. The modified table is symmetric submodular
and retains its zero endpoints. Thus all $2^{N-1}-1$ nontrivial
complement pairs require a query, with the same coupling proof and
matching randomized upper bound as in Theorem~\ref{III:oracle}.
\end{proof}

\section{Real and integral cuts in rank three}

Take a simple rank-three matroid on $E$. Its long lines are the rank-two
flats of size at least three. Each pair of points belongs to at most one
long line. A set of at least three points has rank two precisely when
it is contained in a long line, and rank three otherwise. For a family
$\mathcal L$ of long lines put
\[
 d_p(\mathcal L)=|\{L\in\mathcal L:p\in L\}|,\qquad
 e(\mathcal L)=\sum_{p\in E}(d_p(\mathcal L)-1)_+.
\]
A separating inequality is written $\sum_{S}c_S f(S)\ge0$ for all
$f\in\cut$, with strictly negative value on the rank. Count the
\emph{distinct} sets with $c_S>0$.

\begin{maintheorem}\label{III:lines}
A simple rank-three matroid rank is a real graph cut if and only if
\begin{equation}\label{III:eq:flat}
 e(\mathcal L)\le 2|\mathcal L|-3
 \qquad (|\mathcal L|\ge2)
\end{equation}
for every subfamily of long lines. If this holds there is an integral
realization with at most one auxiliary per long line, one per point on multiple lines, and one for
the rank cap. If it fails, the smallest positive support of any separating
inequality equals the least cardinality of a violating family.
\end{maintheorem}

The equivalence in Theorem~\ref{III:lines} and its extension to certain
higher ranks are proved in \cite[Theorem 11]{ercan}. We give a different
proof to determine the minimum support. It replaces a count in a realizing
network by a linear inequality on the visible table.
The inequalities are the rank-three form of the alternating flat
inequalities for strict gammoids. In the alternating sum of intersection
ranks each point on $d$ selected lines contributes $1-d$ from intersections
of two or more lines. Ingleton and Piff \cite{ip} identified strict
gammoids with duals of transversal matroids and proved that rank-three
gammoids are strict. Here the issue is necessity for \emph{real} capacities
with unrestricted auxiliary variables. The proof will produce an
inequality valid for all graph cuts, including nonmonotone costs.

\begin{lemma}\label{III:balance}
Let $S_1,\ldots,S_m$ be inputs and use nonnegative integer multiplicities
$c_i$. Suppose monotone predicates $b_1,\ldots,b_N$ on $2^{[m]}$ satisfy
\begin{equation}\label{III:eq:bal}
 \sum_j b_j(D)=\sum_{i\in D}c_i \qquad(D\subseteq[m]).
\end{equation}
Set $D_p=\{i:p\in S_i\}$ and $T_j=\{p:b_j(D_p)=1\}$. Then
$\sum_i c_i f(S_i)\ge\sum_j f(T_j)$ for every graph cut, provided
$N=\sum_i c_i$.
\end{lemma}
\begin{proof}\phantomsection\label{III:pf:balance}
Choose optimal lifts of the inputs, and apply the predicates at every
vertex, producing lifts of the outputs. Constants and unary terms
balance. For any two labels $D,D'$ the number of predicates true at
both is at least the number true at $D\cap D'$, which equals the total
input multiplicity there. Hence each negative pair term can only
decrease. Minimizing on the output side proves the inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:lines}]\phantomsection\label{III:pf:lines}
First assume \eqref{III:eq:flat}. Use membership bits $x_p$, one bit $a_L$
per long line, and a bit $b$. Charge
\begin{equation}\label{III:eq:construct}
 \sum_p x_p+\sum_L(2-|L|)a_L+
 \left(3-|E|-\sum_L(2-|L|)\right)b.
\end{equation}
Impose $a_L\le x_p$ for $p\in L$, and let $b=1$ force all the other
bits to one. To evaluate a requested subset, allow the $x_p$ to
increase from their prescribed values. With $b=1$ the value is three.
With $b=0$ and no line selected it is at least the size of the request.
With one line selected it is at least two plus the number requested
outside it. With a family $\mathcal L$ of at least two lines it is at least
\[
 \left|\bigcup\mathcal L\right|+\sum_{L\in\mathcal L}(2-|L|)
 =2|\mathcal L|-e(\mathcal L)\ge3 .
\]
The choices of no line, one containing line, or the cap attain the rank.

For fixed input bits $u_p$, enforce $u_p\le x_p$. If $p$ lies on only
one line, its optimized contribution is $u_p\vee a_L$, already a
submodular quadratic, since $b\le a_L$. If it lies on none, the
contribution is $u_p\vee b$. Retain $x_p$ only at multiple incidences.
Implement implications by integer penalties larger than the range of
\eqref{III:eq:construct}. This proves the construction and its size.

For necessity fix distinct long lines $L_1,\ldots,L_m$, $m\ge2$, as the
inputs of Lemma~\ref{III:balance}. We construct predicates whose total
input rank minus total output rank is
\begin{equation}\label{III:eq:excess}
 2m-3-e(\mathcal L).
\end{equation}
The first predicate is $\ind_{D\ne\varnothing}$. It returns the union,
of rank three. To balance one copy of each input, there remains one
unit at each $i\in D$ with some earlier index in $D$.

Group the earlier lines meeting $L_i$ according to their intersection
point on $L_i$. If there are groups, put all disjoint earlier lines
into the first group. For each group $J$ output the predicate
\[
 \ind_{i\in D}\ind_{D\cap J\ne\varnothing}.
\]
Its terminal set is precisely the corresponding singleton. If there
are no groups, use the same predicate with all earlier indices as one
group, omitting it when $i=1$. Its terminal set is empty. These
singletons have total rank $e(\mathcal L)$, since each incidence after
the first at a point contributes once.

We must balance these predicates on hidden vertices too. For fixed $i$,
let $s$ be the number of groups hit by $D$. We have used an excess of
$\ind_{i\in D}(s-1)_+$ units. For each unordered pair $a,b$ of earlier
indices in different groups, take one extra copy of each of $L_i,L_a,L_b$.
Orient the pair so that $L_a$ meets $L_i$ at a point outside $L_b$.
This is possible because only the first group can contain disjoint lines.
For their label bits $u,v,w$ in order $i,a,b$, the identity
\[
 u+v+w=(u\vee v)+((u\wedge v)\vee w)+(u\wedge v\wedge w)
\]
gives two outputs of rank three, $L_i\cup L_a$ and
$(L_i\cap L_a)\cup L_b$. The last predicate vanishes at every point.
The two outputs therefore spend precisely the six units of input rank.

Use the accumulated last predicates to pay the excess. If $k_J=|D\cap J|$,
the remainder is
\[
 \ind_{i\in D}\left(\sum_{\{J,K\}:J\ne K} k_J k_K-(s-1)_+\right),
\]
where each pair occurs once. This integer function is monotone.
Adding to an occupied group only increases the first sum. Opening a new
group when $s\ge1$ increases the sum by at least $s$ and the subtraction
by one. Opening the first group gives zero. The remainder vanishes on
all terminal labels, since at a point of $L_i$ at most one group is hit.
Output its positive integer level sets as predicates. This completes
\eqref{III:eq:bal} everywhere. Each predicate is true on the full index set,
so evaluating there also gives $N=\sum_i c_i$. The rank difference
is \eqref{III:eq:excess}, proving necessity.

Finally suppose a separator uses fewer positive sets than the smallest
violating family. Keep just those long lines containing one of its
positive sets of size at least three. Such a set picks out at most one
line. The retained family satisfies every bound \eqref{III:eq:flat}. By the
construction it gives a cut table dominating the original rank and
agreeing on every positive set. The separator would have an equally
small or smaller value on this cut, a contradiction. Conversely the
predicates above use positive evaluations only at the chosen lines.
\end{proof}

\begin{corollary}[{\cite[Theorem 11]{ercan}}]\label{III:low}
For every matroid of rank or corank at most three, real cut
representability of its rank is equivalent to integral cut representability
and to being a gammoid.
\end{corollary}
\begin{proof}\phantomsection\label{III:pf:low}
Restriction to a simplification is pinning to zero. Loops may be ignored
and a parallel class replaced by its disjunction, using one bit forced
above the members and monotonicity of rank. Ranks at most two after
simplification are cardinality truncated at the rank, hence integral
cuts. Duality preserves both sorts of expression by
$r^*(X)=|X|-r(E)+r(E\setminus X)$, complementing all bits.

For completeness, an integral realization of a rank gives a linkage
representation. Write it as an integer network with source and sink
plus a constant, and allow terminals to be added to a request, which
preserves the minima by monotonicity. Subtract the minimum for the
empty request by passing to the residual network of an integral maximum
flow. For every side containing the source and omitting the sink the
outgoing residual capacity is the old one minus that flow value. The
source can now be left free, since its residual reachable set avoids
the sink and can always be added at zero extra cost. Attach a fresh
terminal with a unit arc to each old terminal. The new minimum is
$\min_T(r(T)+|X\setminus T|)=r(X)$. Split integral capacities into unit
arcs and use the directed line graph, taking the new arcs as ground
vertices and the arcs into the sink as targets. Integral flow is
equivalent to vertex-disjoint linkage. Conversely vertex splitting with
unit capacities converts any such linkage rank to an integral cut.
\end{proof}

\section{An unbounded number of necessary inputs}

\begin{theorem}\label{III:wheel}
For every $v\ge4$ there is a simple rank-three matroid on $2v-2$
elements whose rank needs exactly $v$ distinct positive evaluations
in a separating inequality. Every proper matroid minor has integral
cut rank. Every proper identification or pinning of its variables
is an integral cut up to a constant.
\end{theorem}
\begin{proof}\phantomsection\label{III:pf:wheel}
Take a wheel graph with $v-1$ rim vertices and one hub. Its edges are
the points of the matroid and its stars are the long lines. This is a
rank-three matroid since distinct proposed lines meet in at most one
point. Explicitly, all pairs are independent, and a pair can be extended
by any point outside its line. An independent triple cannot lie on that
line, proving augmentation.

The incidence count for selected stars is the number of induced edges.
The full graph has $2v-2$ edges. A proper set of $s\ge2$ vertices spans
at most $2s-3$ edges. Without the hub use the cycle bound for $s\ge3$
and simplicity for $s=2$. With the hub the selected rim induces a forest.
Theorem~\ref{III:lines} now gives the support claim.

Erase one incidence between a point and a star, discarding a line
if it shrinks below three points. The full count drops and no other
count increases. The resulting rank is an integral cut. Deletion of
that point agrees with the modified rank. For two identified points
choose a star containing the first but missing the second and erase the
first incidence there. Every affected subset contains the first point
and misses the second, hence disappears on identification. Pinning a
point to one gives contraction and a constant. The remaining claims
follow by iteration.
\end{proof}

In particular no bounded number of input rows suffices for a
characterization by multimorphisms. Each such inequality has at most
as many positive sets as input rows. Even allowing arbitrary coefficients
and arbitrarily many negative sets leaves the obstruction intact.

\begin{proposition}\label{III:approx}
For the wheel rank $r_v$ in Theorem~\ref{III:wheel},
\[
 \frac{1}{2(4v-6)}\le \inf_{f\in\cut}\|r_v-f\|_\infty
 \le \frac{1}{2v}.
\]
\end{proposition}
\begin{proof}\phantomsection\label{III:pf:approx}
Order the hub first, followed by the rim in cyclic order. In the
predicate proof of Theorem~\ref{III:lines}, for every star except the last
keep all earlier indices in one group. Its output contains at most
two distinct points, so the output rank still counts them all.
At the last star use the hub as a group of its own and keep the other
earlier indices together. The two output sets have ranks one and two.
Only $v-2$ cross-group pairs need the triple correction. In each pair
the hub meets the last star outside the other star. Thus the inequality
still has gap one and has $v+3(v-2)$ evaluations on either side. This
proves the lower bound.

For each star discard that entire line. The remaining lines satisfy
the test, and the resulting cut rank differs from $r_v$ only on subsets
of that line of size at least three, where it increases by one.
These exceptional families are disjoint. Average the $v$ cut ranks and
subtract the constant $1/(2v)$.
\end{proof}

\begin{corollary}\label{III:smalltests}
For each fixed $l\ge1$ recognition stays coNP-hard on submodular
inputs satisfying every valid linear cut inequality with at most $l$
distinct positive evaluations. This holds for both the directed and
undirected cones. The input polynomials have degree bounded solely
in terms of $l$. In the undirected case one may also require every
merging of the terminals into at most $l$ groups to have a graph
realization.
\end{corollary}
\begin{proof}\phantomsection\label{III:pf:smalltests}
Fix a wheel with $v>l$, $v\ge4$, and write $d=2v-2$. Let $r$ be its
rank and $r_j$ the rank after discarding star $j$. Use the color
polynomial $p(t)$ from Theorem~\ref{III:hard}. For $s$ in the finite list
$r,r_1,\ldots,r_v$ form
\[
 h_s(x,t)=s(x)-C p(t)\sum_{1\le i<j\le d}x_ix_j -B R(x,t).
\]
Choose a constant $C$ exceeding the sum of absolute nonlinear
coefficients of any listed table. If $p(t)\ge1$, every data slice
at that $t$ is a cut by the monomial argument of Theorem~\ref{III:slices}.
Where $p(t)=0$, the slice is $s$. Thus each $h_{r_j}$ is a cut
for large $B$, and $h_r$ is a cut exactly when every coloring
has a monochromatic edge. All tables are submodular for sufficiently
large $B$, since data pairs already are and the other differences
decrease by $B$.

We spell out the uniform size choice. The finite list of integral
graphs for the $r_j$ comes from Theorem~\ref{III:lines}. At positive
integer levels $p\le q$ the direct monomial constructions have bounded
size depending on $d$, with coefficient norm bounded by a computable
$K_d(q+1)$. Increase $K_d$ to bound the numbers of hidden bits and
the norms in the list at level zero whenever representable, replacing
visible products as in Theorem~\ref{III:slices}. Take $K_d\ge 2^d(1+C)d^2$.
With gate coefficient $3K_d(q+1)$ the gated norm and the residual
sup norm are at most $20 K_d^2(q+1)4^m$ by summing $2^m$ blocks.
Hence $B=100K_d^2(q+1)4^m3^{d+m}$ suffices for the monomial correction
and the mixed differences. With $n=m+d$, the additional norm is at
most $20(n+1)^3 B$ and the hidden count at most
$K_d2^m+n2^n$. For undirected tables use \eqref{III:eq:anchors} on
these $h_s$ with one common coefficient $100(n+J+1)J$, where
$J=100(n+1)^4 B$. All parameters have polynomial bit length.

Now each $h_{r_j}$ dominates $h_r$, and at any given input at most
one of these dominations is strict. The same is true after the
undirected construction, since the split sides read just one data
set and the unsplit sides agree. For any list of at most $l$ positive
evaluations there is therefore a dominating cut agreeing at all
of them. This proves every indicated inequality, with no restriction
on the number of negative terms.

If at most $l$ terminal groups are used, two data bits must be identified
since $d>l$. The proof of Theorem~\ref{III:wheel} makes the identified
rank a cut. Equivalently, choose a star containing just one of the
two and erase that incidence. The modified rank agrees on the
identified inputs. Include these finitely many incidence erasures
in the initial list for the size bound. The corresponding undirected
cut agrees on every grouped input, since equality of the two data
bits survives complementation. Merging its terminals proves the claim.
\end{proof}

\begin{corollary}\label{III:allmerges}
For every even $N\ge8$ there is a normalized symmetric submodular table
outside $\mathcal U_N$ whose every proper merging of terminals belongs
to the corresponding undirected cone.
\end{corollary}
\begin{proof}\phantomsection\label{III:pf:allmerges}
Use $F_B$ for the wheel with $v=N/2$, taking $B$ sufficiently large.
Two identified data bits reduce to the preceding erasure construction.
Identifying the two added terminals leaves just a star.
Identifying a data bit with $p$ or $q$ uses a pin to one or zero
on the oriented split. The resulting table is \eqref{III:eq:anchors}
for that pinned cost plus the edge $B|p-q|$. Take $B$ large enough
for the finite list of cuts given by all these identifications and
pins. The original table fails by restriction to the split.
\end{proof}

\section{How many monotone functions must be retained?}
\begin{corollary}\label{III:retain}
There are undirected extreme rays on $n$ terminals for which every family passing the comparison in Theorem~\ref{III:dual} has doubly exponential size, even if the family is chosen separately for each ray.
\end{corollary}
\begin{proof}\phantomsection\label{III:pf:retain}
By Theorem~\ref{III:dual} a family of size $m$ gives a realization on at most $m$ vertices. Apply the extreme-ray lower bound of Eriksson \cite[Corollary~11]{erik}. An upper bound of doubly exponential order follows by using the full list of monotone functions.
\end{proof}
\begin{research}\label{question-4}
What is the sharp worst-case auxiliary count for representable quartics on $n$ bits? Does bounded polynomial degree force polynomially many auxiliary vertices even when the number of allowed minimizing shores is unrestricted?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}


\begin{thebibliography}{99}\raggedright
\bibitem{bf} P.~Bennett and A.~Frieze, \emph{Binomial random matroids}, \href{https://arxiv.org/abs/2603.10293}{arXiv:2603.10293}.
\bibitem{djpr} E.~Davies, M.~Jenssen, W.~Perkins and B.~Roberts, \emph{On the average size of independent sets in triangle-free graphs}, \href{https://arxiv.org/abs/1606.01043}{arXiv:1606.01043}.
\bibitem{fix} R.~Pendavingh and J.~van der Pol, \emph{Enumerating matroids of fixed rank}, Electron. J. Combin. \textbf{24} (2017), P1.8, \href{https://arxiv.org/abs/1512.06655}{arXiv:1512.06655}.
\bibitem{hpp} R.~van der Hofstad, R.~Pendavingh and J.~van der Pol, \emph{The number of partial Steiner systems and $d$-partitions}, Adv. Comb. (2022), Paper No.~2, \href{https://arxiv.org/abs/1811.11810}{arXiv:1811.11810}.
\bibitem{kss} M.~Kwan, A.~Sah and M.~Sawhney, \emph{Enumerating matroids and linear spaces}, \href{https://arxiv.org/abs/2112.03788}{arXiv:2112.03788}.
\bibitem{pp} R.~Pendavingh and J.~van der Pol, \emph{On the number of matroids compared to the number of sparse paving matroids}, Electron. J. Combin. \textbf{22} (2015), P2.51, \href{https://arxiv.org/abs/1411.0935}{arXiv:1411.0935}.
\bibitem{dev} N.~R. Devanur, S. Dughmi, R. Schwartz, A. Sharma and M. Singh,
\emph{On the approximation of submodular functions},
\href{https://arxiv.org/abs/1304.4948}{arXiv:1304.4948}.
\bibitem{lpp} G. Loho, A. Padrol and G. Poullot,
\emph{Many rays of the submodular cone},
\href{https://arxiv.org/abs/2510.03177v4}{arXiv:2510.03177v4}.
\bibitem{z} S. \v Zivn\'y, \emph{The Complexity and Expressive Power of Valued
Constraints}, D.Phil.\ thesis, University of Oxford, 2009,
\href{https://www.cs.ox.ac.uk/standa.zivny/homepage/publications/SZivny09DPhil.pdf}{Chapter 7}.
\bibitem{zcj} S. \v Zivn\'y, D.~A. Cohen and P.~G. Jeavons,
\emph{The expressive power of binary submodular functions},
Discrete Appl. Math. \textbf{157} (2009), 3347--3358.
\bibitem{cc} D.~A. Cohen, M.~C. Cooper, P. Creed, P.~G. Jeavons and
S. \v Zivn\'y, \emph{An algebraic theory of complexity for discrete
optimization}, SIAM J. Comput. \textbf{42} (2013),
\href{https://doi.org/10.1137/130906398}{doi:10.1137/130906398}.
\bibitem{bao} N. Bao, S. Nezami, H. Ooguri, B. Stoica, J. Sully and M. Walter,
\emph{The holographic entropy cone}, JHEP \textbf{09} (2015), 130,
\href{https://arxiv.org/abs/1505.07839}{arXiv:1505.07839}.
\bibitem{ddd} A. Darmann, J. D\"ocker and B. Dorn,
\emph{An even simpler hard variant of Not-All-Equal 3-SAT},
\href{https://arxiv.org/abs/2412.03395}{arXiv:2412.03395}.
\bibitem{ercan} E. Ercan, \emph{Graph cuts, the fan conjecture and the minimum
number of auxiliary variables}, 2026,
\href{https://doi.org/10.5281/zenodo.25773883}{doi:10.5281/zenodo.25773883}.
\bibitem{ip} A.~W. Ingleton and M.~J. Piff, \emph{Gammoids and transversal
matroids}, J. Combin. Theory Ser. B \textbf{15} (1973), 51--68.
\bibitem{krtv} A. Khan, P. Raghavendra, P. Tetali and L.~A. V\'egh,
\emph{On mimicking networks representing minimum terminal cuts},
\href{https://arxiv.org/abs/1207.6371}{arXiv:1207.6371}.
\bibitem{erik} L. Eriksson, \emph{Doubly exponential lower bounds for exact mimicking networks and extreme holographic rays}, AIRR, version 2, 31 December 2026, \href{https://airr.science/papers/ARR-2026-6RRPV8EZFK8RZA91/ARR-2026-6RRPV8EZFK8RZA91-v2.pdf}{ARR-2026-6RRPV8EZFK8RZA91}.
\end{thebibliography}
\end{document}